\documentclass[12pt,a4paper]{article}
\usepackage[margin=30mm,headheight=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,mathrsfs,enumitem,booktabs,array,tabularx,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\definecolor{ink}{RGB}{22,53,88}
\definecolor{sea}{RGB}{0,96,94}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,bookmarksnumbered=true]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[2]
\title{\bfseries\color{ink}Detecting a Cycle of Prescribed Length Requires Every Adjacency Query}
\author{David Ganz}
\date{December 2026}
\hypersetup{pdfauthor={David Ganz},pdftitle={Detecting a Cycle of Prescribed Length Requires Every Adjacency Query},pdfsubject={Graph evasiveness and deterministic decision trees}}
\begin{document}
\maketitle
\begin{abstract}
For every $3\le h\le n$, deciding whether an undirected graph
on $n$ vertices contains a simple cycle of length exactly $h$
requires all $\binom n2$ adjacency queries in the deterministic
worst case. The cycle may have chords. The result includes
Hamiltonicity and extends to every nonempty set of permitted
lengths of one parity. Hamiltonian path detection is also evasive
at every order $n\ge2$.

For all sufficiently large $n$, the result holds simultaneously
for every nonempty subset of $\{3,\ldots,n\}$, allowing arbitrary
mixtures of parities and gaps. If the shortest permitted length
is at least $500n/\log n$, every correct tree has at least
$2^{(\log_2 n)^2/4000}$ inputs of each answer on which every
pair is queried. All nontrivial longest-path thresholds are
also evasive at all sufficiently large orders.

The proof counts invariant graphs with a sign for each selected
edge orbit. Components of valency two account for the correction to
a subgroup count at even lengths. Near the spanning length we
answer the first two queries negatively and use their endpoints
to join paths in two blocks acted on by translations. The resulting count
depends on the orders of generated subgroups. Partial sums over
binary subspaces give the quantitative bound. For arbitrary lists
we preserve the length by moving a vertex position between two
segments of a cycle.
\end{abstract}
\newpage
\tableofcontents
\newpage

\section{What the last query can decide}\label{sec:intro}

A graph is hidden on $n$ labelled vertices. Choose a pair of
vertices, learn whether it is an edge, and repeat. The choice of
the next pair may depend on everything learned so far. There is
no charge for computation between queries. Suppose the goal is
to decide whether the graph contains a simple cycle of a given
length. Can a deterministic algorithm guarantee that even one
pair will remain unexamined?

\begin{theorem}[Prescribed cycle length]\label{thm:main}
For every $n\ge3$ and every $3\le h\le n$, the deterministic
adjacency-query complexity of containing $C_h$ is exactly
$\binom n2$. The same equality holds for detecting a cycle of
any one of a specified nonempty set of lengths of the same
parity in this range.
\end{theorem}

We consider finite simple undirected graphs. All copies in this paper are
ordinary subgraphs. In particular the vertices along a cycle
are distinct and extra edges are allowed. A complete graph passes
every test in the theorem. An induced cycle test has a different
monotonicity behaviour. The algorithm knows $n$ and the required
lengths before it begins.

In the terminology of decision trees a property requiring all
pairs in the worst case is \emph{evasive}, also called
\emph{elusive}. The theorem holds even when $h$ is chosen after
the order is fixed. Taking $h=n$ gives Hamiltonicity. Taking
$h=n-1$ asks for a cycle missing exactly one vertex without
identifying that vertex. Taking all odd lengths asks whether the
graph is nonbipartite. Taking all even lengths asks for an even
cycle of any size. None of these specializations requires an
assumption on the factorization of $n$.

\begin{theorem}[Uniform lists]\label{thm:headline}
There exists $n_0$ such that for every $n\ge n_0$ and every
nonempty subset $\mathcal L\subseteq\{3,\ldots,n\}$ it is
evasive to decide whether the graph contains a cycle of length in $\mathcal L$.
For $\min\mathcal L\ge500n/\log n$, every correct tree has at
least $2^{(\log_2 n)^2/4000}$ accepting and at least as many
rejecting inputs requiring all pairs.
\end{theorem}

For example, the algorithm may be asked for a cycle whose length
is a perfect square, or a cycle of prime length together with
the option of accepting a spanning cycle. The same threshold
$n_0$ works for these tests and for arbitrary deletions from their
lists that leave them nonempty. Even the number of listed lengths
can grow with the order. The distinction from the first theorem
is the order cutoff for unrestricted mixtures of parities.

\subsection{Exact order, thresholds and paths}

For a graph $G$ let
\[
 \Lambda(G)=\{j:G\text{ contains }C_j\},\qquad
 F_{n,\mathcal L}(G)={\bf1}_{\Lambda(G)\cap\mathcal L\ne\varnothing}.
\]
Avoidance of all listed cycles is the complementary answer, so
every query bound holds for avoidance as well. The property is
increasing under adding an edge. Every permitted length is
indispensable to the description. On $C_j$ with $n-j$ isolated
vertices, the answer is exactly the membership bit of $j$ in
$\mathcal L$. Thus the uniform assertion at order $n$ treats
$2^{n-2}-1$ distinct nonconstant properties. It concerns an OR
of tests. Requiring a cycle at \emph{each} of several lengths
is a different problem.

A path will be measured by its number of vertices. Write $P_m$
for the path on $m$ vertices, which has $m-1$ edges. The same
techniques give the following companion.
\begin{theorem}[Paths]\label{thm:pathmain}
The test for a Hamiltonian path is evasive for every $n\ge2$.
For all sufficiently large $n$, containment of $P_m$ is evasive
for every $2\le m\le n$.
\end{theorem}

For paths the longest-path threshold $m$ is identical to the
test for $P_m$. For cycles, a threshold $m$ asks for the list
$\{m,m+1,\ldots,n\}$. If $n>m$, the bare cycle $C_n$ satisfies
this threshold and fails the exact $m$ test. A procedure for
the threshold may use witnesses of several orders. Even proving
the exact test separately for every order does not by itself
bound the cost of this procedure.

\begin{example}[Why a disjunction needs a proof]
On three Boolean variables $x,y,z$ consider
$x\lor(y\land z)$ and $y\lor(x\land z)$. Each has a nonzero
coefficient at $xyz$ in its real multilinear polynomial. A tree
of depth two gives a polynomial of degree at most two, by summing
the products of branch indicators at accepting leaves. Thus each
test requires all three bits. Their OR is $x\lor y$ and ignores
$z$. This example concerns the inference for increasing functions
in general. For cycle lists we compute directly with the combined
acceptance condition.
\end{example}

\subsection{Where the proofs are completed}

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}X l l@{}}
\toprule
Test & Range & Proof\\
\midrule
Even $h<n$ & Every order & Theorem~\ref{thm:even}\\
Odd $h\le n-2$ & Every order & Theorem~\ref{thm:odd}\\
$h=n$ or $n-1$ & Every valid order & Section~\ref{sec:endpoints}\\
All allowed lengths odd & Every order & Theorem~\ref{thm:oddfamily}\\
All allowed lengths even & Every order & Corollary~\ref{cor:evenlist}\\
Certain mixed lists with omissions & Every valid order & Theorem~\ref{thm:topthree}\\
Hamiltonian path & $n\ge2$ & Theorem~\ref{thm:ham}\\
Arbitrary list above $n/2+cn/\log n$ & Large $n$, $c>50$ & Theorem~\ref{thm:window}\\
Longest path or cycle threshold & Large $n$ & Theorem~\ref{thm:long}\\
Every nonempty cycle list & Large $n$ & Theorem~\ref{thm:all}\\
Two known nonedges & Selected lengths & Corollary~\ref{cor:host}\\
\bottomrule
\end{tabularx}
\end{center}

\begin{proof}[Assembly of the three statements]
For a single length the first three lines exhaust all cases.
For a list of one parity use the next two lines. These give
Theorem~\ref{thm:main}. The unrestricted list result includes the numerical
count in Theorem~\ref{thm:headline}. For Theorem~\ref{thm:pathmain}
combine the spanning path argument and the path part of
Theorem~\ref{thm:long}. For $m=2$ the all-negative transcript
forces every pair to be queried. In each case asking all pairs
is the matching upper bound.
\end{proof}

\section{Relation to graph evasiveness}\label{sec:literature}

\subsection{The order and the pattern are independent parameters}

Rosenberg \cite{RRosenberg} asked about the cost of recognizing
graph properties by queries. The sharpened formulation of Best,
van Emde Boas and Lenstra \cite{RBest}, usually called the
Aanderaa--Karp--Rosenberg conjecture, predicts evasiveness for
every nonconstant monotone graph property. Rivest and Vuillemin
\cite{RRV} proved a quadratic lower bound. Subsequent improvements
include Kleitman and Kwiatkowski \cite{RKK}, Kahn, Saks and
Sturtevant \cite{FKSS}, Korneffel and Triesch \cite{RKT} and
Scheidweiler and Triesch \cite{RST}. The latter give leading
constant $1/3$ in units of $n^2$. For prime-power orders the
topological method of Kahn, Saks and Sturtevant gives the full
bound. We use its group-action principle at composite orders
and on restricted query trees. Miller \cite{FMiller} provides
an account of the fixed-point method.

One way to divide the conjecture into concrete questions is
to prescribe the minimal accepted graphs. For example, the
clique theorem of Bollob\'as \cite{RBollobas} treats containment
of $K_r$ for every $2\le r\le n$. Its triangle case overlaps
the first length in Theorem~\ref{thm:main}. Every increasing
graph property can be specified by containment of some member
of its family of minimal accepted graphs, by deleting edges
until no further deletion preserves acceptance. For the present
problem those minimal graphs consist of a single permitted
cycle and isolated vertices. This is a substantive restriction
on the family. In particular a minimal graph cannot have two
intersecting cycles.

For a fixed graph $H$ with an edge, write $D_H(n)$ for the query
complexity of containing $H$ and put $M=\binom n2$. Chakrabarti,
Khot and Shi \cite[Theorems~5.1, 5.3 and 5.5]{RCKS} give
evasiveness on arithmetic progressions, eventual evasiveness
for fixed bipartite patterns and results for monotone combinations.
In particular a fixed even cycle already falls within their
eventual theorem. Babai, Banerjee, Kulkarni and Naik
\cite[Theorem~1.3]{RBBKN} obtain $D_H(n)\ge M-O_H(1)$ and
give an eventual conclusion under a hypothesis on primes.
Ruilin Shi \cite[Theorems~1.1 and 1.2]{RShi} proves the eventual
result for a fixed graph and for a fixed finite family, using
congruences for several primes. The latter result applies to
every fixed nonempty finite set of cycle lengths.

To isolate the difference, take a fixed nonempty finite list $L$
of integers at least three. The fixed-family conclusion has the
form
\[
 \forall L\ \exists n_0(L)\ \forall n\ge n_0(L):
                   \quad D(F_{n,L})=\binom n2 .
\]
Here $D$ is deterministic query complexity and the cutoff can
be taken at least $\max L$. Theorem~\ref{thm:headline} gives
\[
 \exists n_0\ \forall n\ge n_0\
 \forall\varnothing\ne L\subseteq\{3,\ldots,n\}:
                   \quad D(F_{n,L})=\binom n2 .
\]
The first assertion alone need not say anything about $L=\{n\}$
at the order where it first fits. For one parity our result
further removes the order cutoff. The argument here does not
require Shi's theorem or its number-theoretic input.

\subsection{Prior exact cases and the role of injectivity}

Gao \cite{HGao} studied Hamiltonicity at orders $p+1$, $pq$
and $pq+1$ for distinct primes in the products. The endpoint
argument below uses independent regular actions on blocks which
need not have prime order. Triesch \cite{TTr1,TTr2} established
exact results for special classes of graph properties. In
particular, when all odd lengths are permitted, rejection is
bipartiteness, a case of the theorem on decreasing properties
consisting only of bipartite graphs \cite{TTr2}. For a proper
sublist of the odd lengths the missing odd cycle with isolates
gives a nonbipartite rejecting graph. Yao's theorem \cite{TYao}
on monotone bipartite graph properties concerns a prescribed
bipartition of the input and the possible pairs across it.
Here the input includes the internal pairs on both sides of
every cut. Although some orbit graphs are bipartite, their
internal pairs are essential variables in our signed sums.

Similarly, a homomorphism from $C_h$ records a closed walk
of length $h$. When $h$ is even the walk can traverse a single
edge back and forth. When $h$ is odd and at least five it may
go once around a triangle and fill the remaining even number of
steps by backtracking. These targets can be padded by isolated
vertices to the original order and still fail to contain $C_h$.
Thus a reduction that simply replaces the embedding by a
homomorphism loses the question of distinct vertices. Our
component calculations keep the number of available distinct
vertices as a parameter. For comparison of the two containment
models in quantum query complexity see Kulkarni and Podder
\cite{RKP}.

The signed sum below can also be viewed as a polynomial
coefficient. Alternating enumerators play a role in other
computational questions, for example the counting problems
studied by Curticapean and Neuen \cite{RCN}. In our use the
variables of the polynomial can already represent whole sets
of adjacency bits. The passage from that coefficient to the
number of hard inputs for the original graph uses homology.

Finally the query model matters. Sun and Wang \cite{RSW}
give a general bounded-error randomized query lower bound of
order $n^{3/2}$ in the cited preprint version. Our counts
are statements about each deterministic tree individually.
The inputs forcing its last query can depend on the tree.
These counts alone do not exhibit a distribution on which
every bounded-error randomized algorithm has quadratic cost.

\section{A guide to the proof}\label{sec:guide}

\subsection{How to use a symmetry the algorithm does not have}

Imagine first requiring the hidden graph to be invariant under
a group of permutations of the vertices. This produces a much
smaller problem, since an orbit of pairs now has a single bit.
On its own this restriction can destroy any prospect of a sharp
lower bound. For instance if the group is transitive on pairs,
one query identifies the entire invariant graph.

Instead assign weight $+1$ to a choice of an even number of
present orbits and $-1$ to an odd choice. Add the weights of
accepting choices. For the transitive example, if the empty
graph fails and the complete graph passes, the sum is $-1$.
Theorem~\ref{thm:fixed} says that, under a condition on the
group, the absolute value of this integer is a lower bound
on the number of full-depth inputs of each answer in the
\emph{unrestricted} problem. The proof goes through the complex
of rejecting graphs. A short decision tree forces its homology
to be small. Smith's inequality and a trace calculation compare
that homology to the signed count. The algorithm need have no
symmetry, and the full-depth inputs certified in this way need
not be invariant.

If a particular count vanishes, one can sometimes change the
group while keeping the same vertex orbits. Another possibility
is to wait for a query, answer it negatively, and choose a group
fixing its endpoints. A lower bound on all remaining queries at
that node suffices. We will do this even for two queries, without
specifying which pairs the algorithm asks.

\subsection{What a difference contributes}

Consider thirteen vertices labelled by residues modulo thirteen.
There are six edge orbits under translation, one for each pair
of opposite nonzero differences. Each orbit alone is a cycle
of length thirteen. With at least two orbits present, every
even cycle length from four through twelve occurs, by the
theorem of Alspach, Bendit and Maitland \cite{LABM}. For any
one such length the accepting sum is therefore
\[
                        (1-1)^6-1+6=5 .
\]
Even though there are just six variables in this count, it
certifies five inputs of each answer requiring all seventy-eight
pairs. For composite orders a difference can visit only part of
the graph. The generated subgroup keeps track of that part.
The total weight for each subgroup is its M\"obius number.
For the exact even test we correct that number by removing
the selections of valency two that have the wrong cycle length.

Odd tests need a different observation. A complete bipartite
graph has no odd cycle. Add one internal edge and it immediately
has many odd lengths, obtained by completing that edge with
an alternating path. With the cut absent we can arrange for
one side to be too small to contain a witness. Its internal
choices then cancel. With the complete cut present, acceptance
can depend just on whether \emph{any} internal edge occurs.
This gives the odd-length calculation without computing the odd
girth of a circulant.

\subsection{How two absent pairs become required edges}

For near-spanning cycles, let the algorithm choose its first
two pairs and answer both negatively. Denote the pairs by
$e,f$ and their union by $S$. On the other vertices take
two independent translation actions. A vertex in $S$ either
sees an entire block or sees none of it. All pairs between
the blocks form a single orbit.

When that orbit is present, an exchange of two edges of a
cycle can make a whole internal orbit irrelevant. With the
orbit absent, the cycle must travel through $S$ to move between
blocks. Suppose two vertices of $S$ both see the same block.
If their mutual edge is free, then using an internal edge
of that block we can eliminate their mutual edge from a
witness while preserving its length. Toggling this free pair
cancels both choices. The only pairs immune to this cancellation
are $e,f$ themselves. These are precisely the edges known to
be absent.

After the cancellations, a path through a block acts as a
substitute for a missing edge. Contracting the path gives
a formal edge on $S$. At three vertices the formal edges
need one further edge to close a triangle. At four they need
one of two matchings. The signed answer is the same for both
query patterns. Expanding the formal edges is possible exactly
when the available component sizes can supply enough vertices.

\subsection{Why a range of lengths leads to binary dimensions}

A spanning witness must cover each block. A shorter witness can
afford to use one component of a disconnected block. If the
generated subgroup has index $k$ in a block of order $a$, that
component has order $a/k$. When only one component can be used,
the loss is $a(1-1/k)$. The orbit sum then becomes a weighted
count of subgroups with bounded total loss.

We choose the two block sizes so that every eligible subgroup
contains the full odd part of its group. Its remaining choice
is a subspace over the binary field. The contribution of one
dimension $i$ is a signed power of two times the number of
$i$-subspaces. Partial sums at the two ends of the dimension
range have a closed form. Farther from the spanning length
we need an interval in the middle. Here the multiplicity of
every dimension is odd, so the smallest positive dimension
in the interval controls the power of two dividing the sum.

For very short lengths there is a simpler operation. Write
the order as a sum of large primes and translate each prime
block separately. If a short even length is allowed, any
selected rectangle between two blocks suffices. Thus rejection
factors over the blocks. A product of three or four small
calculations replaces the analysis of how a cycle might traverse
many components. This last argument is where the theorem on
almost equal prime summands enters.

\section{An integer obstruction after a query prefix}\label{sec:fprefix}

We will count completions after specifying a small number of answers.
The count takes place on orbits of the remaining queries. Its absolute
value also bounds how many inputs force the last query. We give the
proof because two changes in the ground set, first by a decision-tree
restriction and then by passage to orbits, make both the signs and the
normalization important.

\subsection{The test and its quantifiers}

A deterministic query tree for a function of a finite set $E$ of bits
chooses a bit at each internal node, branches on its value, and returns
an answer at a leaf. Put $M=|E|$. A path querying all $M$ distinct
bits determines a unique input. We call such an input a
\emph{full-depth input}. We count distinct queries, since a repeated
query can be answered from the previous transcript. Suppressing
repetitions leaves the set of full-depth inputs unchanged.

Identify an input with its set of present bits. Let $f:2^E\to\{0,1\}$
be increasing. At a node of a tree without repeated queries write
$A$ for the bits already answered one and $B$ for those answered
zero. The remaining set is $U=E\setminus(A\cup B)$ and the residual
predicate is
\[
                         f_A^B(S)=f(A\cup S),\qquad S\subseteq U.
\]
Every such assignment reaches the given node. Indeed the previous
choices of queries were functions of answers already specified.
We use a group $G$ of permutations of $U$ preserving $f_A^B$.
A group acting on $E$ and preserving $f,A,B$ induces such an
action. The action need not be faithful, and the algorithm need
not respect any symmetry.

For the orbit set $\mathcal O=U/G$, define the integer
\begin{equation}\label{eq:fsum}
 \mathcal S_G(f_A^B)
   =\sum_{\mathcal I\subseteq\mathcal O}
          (-1)^{|\mathcal I|}
          f_A^B\left(\bigcup_{O\in\mathcal I}O\right).
\end{equation}
The exponent counts selected orbits. An orbit of even size has
the same sign contribution as an orbit of odd size. Already
specified bits contribute no sign.

\begin{theorem}[Signed orbit test]\label{thm:fixed}
Suppose $U\ne\varnothing$ and $G$ has a normal subgroup $P$ of
prime-power order, possibly trivial, such that $G/P$ is cyclic.
Then at least $|\mathcal S_G(f_A^B)|$ rejecting inputs and at least
$|\mathcal S_G(f_A^B)|$ accepting inputs extending the transcript
force all $M$ queries in the given tree. In particular a nonzero sum
forces worst-case depth $M$.
\end{theorem}

The qualitative obstruction is the familiar fixed-point argument of
Kahn, Saks and Sturtevant \cite{FKSS}, using the normal subgroup and
cyclic quotient case of Oliver's theory \cite{FOliver}. Miller's
survey \cite[Theorem~1.2 and the subsequent discussion]{FMiller}
explains the group condition. For the quantitative form we use the
bound by homology on the number of evasive faces, as in Jonsson
\cite{FJonsson}, followed by the Smith inequality and the elementary
trace formula. Below we prove all parts of this implication.

If $f_A^B$ is constant the sum is zero, since $\mathcal O$ is
nonempty. Thus a nonzero sum proves that the residual problem admits
both outcomes. This observation is useful when establishing the
existence of a prefix. Suppose, for example, that for each possible
first queried pair $e$ the sum is nonzero on the branch where $e$
is absent. A correct tree must query some first pair, since even one
such restriction is nonconstant. Whichever pair is queried, use its
corresponding group. For two absent pairs one must justify reaching
the second query. If for each $e$ there exists a different $f'$ such
that the two-absence restriction is nonconstant, the restriction
after $e$ is absent is already nonconstant. A second query must
then occur, and the argument must apply to the actual pair chosen
by the tree.

More generally if the same lower bound is available at several nodes
on pairwise disjoint branches, the counts of full-depth inputs add.
For two group actions at the \emph{same} node one can always take the
larger bound. Addition is unwarranted in that case, since the two
counts may concern exactly the same inputs.

\subsection{Signs and orbit choices}

The sum \eqref{eq:fsum} is, up to a global sign, a coefficient of a
Boolean polynomial. Give one variable $x_O$ to each free orbit.
For any Boolean function $g$ on these variables its multilinear
representative is
\[
 \sum_{\mathcal I\subseteq\mathcal O}
 g(\mathbf1_{\mathcal I})
      \prod_{O\in\mathcal I}x_O
      \prod_{O\notin\mathcal I}(1-x_O).
\]
Evaluation on the cube proves the identity there. Successive
restriction to zero and one in each variable shows uniqueness.
Taking $g$ to be the response to the orbit choices gives coefficient
$(-1)^{|\mathcal O|}\mathcal S_G(f_A^B)$ at the product of all
variables. This coefficient belongs to a compressed problem. A
degree argument on that problem alone would count at most
$|\mathcal O|$ variables. Theorem~\ref{thm:fixed} translates the
integer back to the \emph{original} query count.

We record three elementary rules for evaluating it. For a finite
set of variables $V$ and an event $\mathcal A\subseteq 2^V$ put
\[
                 w_V(\mathcal A)=\sum_{I\in\mathcal A}(-1)^{|I|}.
\]
The unrestricted sum is $0$ if $V$ is nonempty and $1$ otherwise.
On a disjoint decomposition $V=V_1\sqcup V_2$, if the event is the
conjunction of independent events on $V_1$ and $V_2$, the weight is
the product of their weights. This follows by multiplying the sums.
In particular, forcing an individual bit present contributes $-1$,
and forcing it absent contributes $1$.

If the variable $v$ is irrelevant to the event, the choices
$I$ and $I\triangle\{v\}$ cancel. One can choose $v$ separately
on the fibres of an initial assignment of some variables, provided
$v$ is still free and toggling it preserves the event across the
entire fibre. A more general pairing which chooses $v$ as a function
of the whole input must be an involution. Existence of an irrelevant
bit at each individual input does not by itself prove cancellation.

Finally the union of two events satisfies the ordinary
inclusion-exclusion identity
\[
 w_V(\mathcal A\cup\mathcal B)=
 w_V(\mathcal A)+w_V(\mathcal B)-w_V(\mathcal A\cap\mathcal B).
\]
For example partition four variables into two pairs. The event that
at least one pair is fully selected has weight $-1$. Each pair by
itself leaves two free variables, and the intersection selects all
four. This example accounts for a sign that occurs when a cycle has
two possible ways to connect two disjoint prescribed edges.

\section{From a decision tree to homology}\label{sec:fchains}

\subsection{Augmented chains}

For a finite set $V$, a complex $D$ on $V$ is a downward closed
family of subsets of $V$. Its members are faces. The void complex
has no faces, while $\{\varnothing\}$ has one face. We permit an
element of $V$ to belong to no face. This is useful when a remaining
bit forces acceptance by itself.

Take coefficients in a field $K$ and choose an ordering of $V$.
We use augmented chains in cardinality grading. Thus $C_j(D;K)$
has a basis of oriented faces of size $j$, each written in the
chosen order. Permuting a list multiplies it by the sign of the
permutation. A list with a repetition represents zero. The boundary
of a list of size $j\ge1$ is
\[
 \partial[v_1,\ldots,v_j]=
    \sum_{i=1}^j(-1)^{i-1}
      [v_1,\ldots,\widehat v_i,\ldots,v_j].
\]
The empty face has boundary zero. The formula squares to zero by
pairing the two orders of deleting any pair of entries. Write
$H_j(D;K)$ for its homology, the usual reduced homology in degree
$j-1$. Put
\[
 \beta_j(D;K)=\dim_K H_j(D;K),\qquad
 \beta(D;K)=\sum_j\beta_j(D;K),
\]
taking chain spaces outside their range to be zero. The void
complex has $\beta=0$, while $\{\varnothing\}$ has $\beta_0=1$.
For a nonempty simplex or a cone with apex $v$, the map adjoining
$v$ at the beginning of the list has
$\partial h+h\partial=1$, including on the empty face. Thus every
cycle is a boundary. We call a complex with this last homology
property acyclic over $K$.

For a short exact sequence of finite chain complexes
$0\to C'\to C\to C''\to0$ we will use exactness of
\[
 H_{j+1}(C'')\longrightarrow H_j(C')\longrightarrow H_j(C)
                   \longrightarrow H_j(C'').
\]
The first arrow lifts a cycle and takes its boundary. This lies in
$C'$ and another lift changes it by a boundary in $C'$. A change by
a boundary of the original cycle can be lifted by taking the boundary
of a lift, with no effect on the result. An element in the kernel of
$H_j(C')\to H_j(C)$ bounds a chain of $C$ whose projection is a
cycle, so it is in the image of the first arrow. A cycle in $C$
whose image bounds in $C''$ can be changed by the boundary of a lift
to lie in $C'$. These arguments also prove the opposite inclusions
and give the exactness assertions we need.

\subsection{A bound by the number of queries used}

Let $D$ be the rejection complex of an increasing function on
$2^V$. In a tree $\mathcal T$ for this function let $L_j$ count
inputs of size $j$ which are rejected and on which every bit in $V$
is queried. Here size means number of present bits.

\begin{proposition}[Evasive faces {\cite{FJonsson}}]\label{prop:ffaces}
For every field $K$ one has $L_j\ge\beta_j(D;K)$. If $V$ is
nonempty, at least $\beta_j(D;K)$ accepting inputs of size $j+1$
also require all the queries.
\end{proposition}
\begin{proof}
Remove repeated queries and stop at any node on which the answer is
constant. Pruning can only decrease the counts. We first consider
rejection and induct on $|V|$. When $V$ is empty the unique input
uses every available bit. If rejected it gives the generator in
degree zero and otherwise the complex is void. On a nonempty ground
set a constant test gives either a simplex or the void complex,
both acyclic.

In all other cases let $v$ be the first query. On $V\setminus\{v\}$
the two rejection complexes are
\[
 D_0=\{S:S\in D,\ v\notin S\},\qquad
 D_1=\{S:S\cup\{v\}\in D,\ v\notin S\}.
\]
The first includes as a subcomplex of $D$. In the quotient by its
chains every remaining face has the form $[v,S]$ with $S\in D_1$.
The boundary becomes $-[v,\partial S]$ since the term deleting $v$
is killed. Consequently the quotient has homology in degree $j$
equal to $H_{j-1}(D_1;K)$. Exactness gives
\[
          \beta_j(D;K)\le\beta_j(D_0;K)+\beta_{j-1}(D_1;K).
\]
The two terms bound from below the corresponding subtree counts
by induction. A full path in either subtree gives a full path in
$\mathcal T$ and the present branch adds one to the input size.
This proves the first assertion.

In a pruned tree each last query on a full path has two leaf
children of opposite answers. Monotonicity makes the absent branch
reject and the present branch accept. Pairing the inputs at these
leaves gives the second assertion. Both paired paths also use every
query in the original tree.
\end{proof}

At the node with prefix $A,B$, apply this proposition to $V=U$ and
$D=\{S\subseteq U:f_A^B(S)=0\}$. A full path in its subtree uses
all of $U$, hence all of $E$ on including the prefix. We have reduced
Theorem~\ref{thm:fixed} to the following bound for some field $K$, as follows.
\begin{equation}\label{eq:ftarget}
                       |\mathcal S_G(f_A^B)|\le\beta(D;K).
\end{equation}
The integer on the left can be large even when divisible by the
characteristic used to estimate the right side. Retaining its
absolute value will require one change of coefficients.

\section{Orbit complexes and the trace calculation}\label{sec:fsmith}
\subsection{Subdivision and the meaning of a fixed simplex}

Let $G$ permute the elements of $V$, preserving the complex $D$.
Write $D^G$ for the complex on $V/G$ whose faces are collections
of orbits with union in $D$. A union of orbits is exactly a
setwise invariant subset of $V$. A single such subset can contain
no fixed elements of $V$, which is why passing to a complex on the
fixed vertices of $D$ would generally be incorrect.

The barycentric subdivision $\operatorname{sd}D$ has as vertices
the nonempty faces of $D$ and as faces the strictly increasing
flags of such faces, including the empty flag when $D$ is nonvoid.
Set the subdivision of the void complex to be void. For any
subgroup $H$ the pointwise fixed subcomplex of
$\operatorname{sd}D$ is naturally
$\operatorname{sd}(D^H)$. Indeed a stable flag is fixed entry by
entry since all cardinalities in it are different. Its entries
correspond to the nonempty faces of $D^H$, with inclusions unchanged.
This identification respects the action of any element normalizing
$H$.

Here are the homological details of subdivision, to make explicit
the field and augmentation conventions in the fixed-set proof.
The argument is the simplicial carrier construction
\cite{FMunkres}. For a face $[v_1,\ldots,v_j]$ send it to
\begin{equation}\label{eq:fsub}
 \sum_{\sigma\in\mathfrak S_j}\operatorname{sgn}(\sigma)
     [S_1^\sigma,\ldots,S_j^\sigma],\qquad
 S_i^\sigma=\{v_{\sigma(1)},\ldots,v_{\sigma(i)}\}.
\end{equation}
The empty face maps to the empty flag. This is a chain map $s$.
For deletion of a nonfinal entry in the flag, the two possible
orders of inserting the two intervening elements cancel. Deletion
of the last entry gives the subdivision of the boundary. In detail,
if the last inserted element was $v_i$, moving it to the end
contributes $(-1)^{j-i}$ and the deletion contributes $(-1)^{j-1}$,
with product $(-1)^{i-1}$ as required.

For a reverse chain map $r$ choose the least vertex in each nonempty
face and map a flag to the corresponding list of choices. Its entries
belong to the largest member of the flag. The empty flag maps to
the empty face. When entries repeat, the boundary formula is
consistent with the zero convention. If deleting one entry can
eliminate all repetitions, just two deletions have this property,
and their order signs after orienting the lists cancel. Otherwise
all terms map to zero. This proves the chain assertion.

To see that the two composites induce identities, use the following
observation. Suppose two chain maps agree on the empty face and
send the basis chain of each nonempty face $S$ into an acyclic
subcomplex $B(S)$ of the target, where the $B(S)$ are nested under
face inclusion. Construct a homotopy $h$ from $f$ to $g$ supported
in these subcomplexes by setting $h$ zero on the empty face.
Inductively the chain
\[
                      f(S)-g(S)-h(\partial S)
\]
lies in $B(S)$ and has zero boundary by the homotopy equation
already proved on proper subfaces. Fill it there to define $h(S)$.
This gives $\partial h+h\partial=f-g$ on a basis and hence on all
chains. In particular the maps are equal on homology.

For $rs$ and the identity on $D$ take the simplex of subfaces of
$S$. For $sr$ and the identity on the subdivision take, for each
nonempty flag, the subdivision of the simplex on its largest member.
This last complex is a cone with that member as apex. Both choices
are nested. Thus subdivision preserves the homology dimensions over
every field, also in the two cases with no vertices where the claim
is immediate.

\subsection{Smith's inequality for a prime-order action}

We prove the total Betti bound from Smith theory
\cite{FSmith,FMiller} in a form allowing any prime. The use of
two complementary powers of a nilpotent operator is important
when the normal subgroup has odd order.

\begin{lemma}\label{lem:fsmith}
Let $P$ be a finite $p$-group acting by permutations on a complex
$D$ as above. Then
\[
              \beta(D^P;\mathbb F_p)\le\beta(D;\mathbb F_p).
\]
\end{lemma}
\begin{proof}
First let the group have order $p$ with generator $\tau$. Work on
the subdivision so each stable face is fixed pointwise. Orient
flags by inclusion, so the action permutes the chain basis without
sign changes. Let $C=C(\operatorname{sd}D;\mathbb F_p)$, let $B$
be the chains on the pointwise fixed flags, and set
\[
              T=1-\tau,\qquad W_i=T^i C\quad(1\le i<p).
\]
All are chain subspaces or chain maps as appropriate. We have
$T^p=0$. In each degree a one-element orbit spans a line in
$B$ killed by $T$. On a free orbit the span is the regular
cyclic module, identified with
$\mathbb F_p[t]/(t^p)$ so that $T$ acts by multiplication by $t$.
Indeed take one flag as a generator and identify its translates
with the powers of $1-t$ through degree $p-1$. These powers are
a basis by their respective degrees and nonzero leading
coefficients. It follows that
\[
                 \ker T^i=B\oplus W_{p-i}\qquad(1\le i<p).
\]
This degreewise equality is an equality of chain complexes because
the boundary preserves $B$ and commutes with $T$. In particular
the empty flag, when present, belongs to $B$.

For any finite chain complex $L$ over the current field write
$b(L)=\sum_j\dim H_j(L)$. Use the short exact sequence
\[
    0\longrightarrow B\oplus W_{p-i}\longrightarrow C
                   \xrightarrow{T^i} W_i\longrightarrow0 .
\]
Exactness gives
\[
 \dim H_j(B)+\dim H_j(W_{p-i})
    \le \dim H_j(C)+\dim H_{j+1}(W_i).
\]
Summing yields $b(B)+b(W_{p-i})\le b(C)+b(W_i)$.
The same inequality for $p-i$ cancels the two auxiliary terms
upon addition, giving $2b(B)\le2b(C)$ over the integers. By the
flag identification and subdivision invariance this proves the
order-$p$ case.

If $P$ is nontrivial its center has order divisible by $p$ by
the class equation, since noncentral conjugacy classes have sizes
divisible by $p$. Taking a suitable power of a nonidentity central
element yields a central subgroup $Z$ of order $p$. The quotient
$P/Z$ acts on $D^Z$. A collection of $Z$-orbits forming a
$P/Z$-orbit has union a single $P$-orbit, and the definition of
a face on either side gives
\[
                          (D^Z)^{P/Z}\cong D^P .
\]
Apply the order-$p$ case to $Z$ and the induction hypothesis to
$P/Z$, starting with equality for the trivial group.
\end{proof}

\subsection{The cyclic quotient over the rationals}

We now take $P$ normal in $G$ with $G/P$ cyclic. Fix $p$ as in
Lemma~\ref{lem:fsmith}, taking any prime if $P$ is trivial. Set
$L=D^P$. Passing to rational coefficients gives
\begin{equation}\label{eq:fchange}
 \beta(L;\mathbb Q)\le\beta(L;\mathbb F_p)
                    \le\beta(D;\mathbb F_p).
\end{equation}
The first step follows directly from the boundary matrices. For an
integer matrix, a minor nonzero modulo $p$ is nonzero over
$\mathbb Q$. The dimension of homology in degree $j$ equals the
dimension of the chain group minus the ranks of the two adjacent
boundary maps. Thus changing from $\mathbb F_p$ to $\mathbb Q$
cannot increase that dimension.

For a complex $K$ put
\[
                       \sigma(K)=\sum_{S\in K}(-1)^{|S|}.
\]
For a nonvoid complex this equals one minus its usual Euler
characteristic, using zero for the Euler characteristic of an empty
realization. We work directly with $\sigma$, so the void complex
also has an unambiguous value, namely zero.

\begin{lemma}[Cyclic trace]\label{lem:ftrace}
If $g$ generates the action of $G/P$ on $L$, then
\[
 \sigma(D^G)
   =\sum_j(-1)^j
       \operatorname{tr}\bigl(g\mid H_j(\operatorname{sd}L;\mathbb Q)\bigr).
\]
Consequently $|\sigma(D^G)|\le\beta(L;\mathbb Q)$.
\end{lemma}
\begin{proof}
We detail the augmented Lefschetz trace calculation. For a finite
chain complex with chain endomorphism $g$, write $Z_j$ for its
cycles and $B_j$ for its boundaries. Both are stable under $g$.
The trace on the chain group in degree $j$ is the sum of the
traces on $B_j$, $Z_j/B_j$ and $C_j/Z_j$. This follows by taking
a basis adapted to the two nested subspaces. The last quotient
is equivariantly isomorphic to $B_{j-1}$ by the boundary map.
Taking the alternating sum cancels the two boundary traces and
leaves the alternating sum on homology.

Apply this identity on $\operatorname{sd}L$ with flags oriented
by inclusion. The trace on chains counts exactly the fixed flags,
including the empty flag if it occurs. The fixed flags form the
subdivision of $L^{G/P}$ because $g$ generates the quotient action.
As in the proof of Lemma~\ref{lem:fsmith}, $L^{G/P}$ is $D^G$.
Therefore the alternating chain trace is
$\sigma(\operatorname{sd}(D^G))=\sigma(D^G)$, the equality following
from subdivision invariance and the trace identity for the identity
map. This proves the formula.

Over $\mathbb C$ all eigenvalues of $g$ on each homology group
are roots of unity since $g$ has finite order. The absolute value
of the trace is at most the dimension. Taking the sum gives the
claimed inequality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fixed}]
Since $\mathcal O$ is nonempty, the unrestricted sum of signs of
orbit selections is zero. The rejecting selections are exactly
the faces of $D^G$, giving
\[
 \mathcal S_G(f_A^B)=-\sigma(D^G),\qquad
 |\mathcal S_G(f_A^B)|\le\beta(D^P;\mathbb Q)
                      \le\beta(D;\mathbb F_p).
\]
This is \eqref{eq:ftarget}, by Lemma~\ref{lem:ftrace} and
\eqref{eq:fchange}. Proposition~\ref{prop:ffaces} at the prefix
gives the result.
\end{proof}

A nonzero signed sum here is an integer obstruction, even when
its reduction modulo $p$ is zero. For instance a sum of $-2$ with
a normal 2-subgroup gives at least two inputs of each answer.
The field of characteristic two is used for the rank inequality
in Smith theory. The trace is subsequently evaluated over
$\mathbb Q$, where the integer two is retained.

\subsection{Choosing the group and checking the hypotheses}

We spell out several group choices that turn the abstract test
into counts on graph orbits. In a cyclic action the normal subgroup
can be trivial. For independent translations on two disjoint cyclic
blocks of orders $a,b$, the group is $C_a\times C_b$, where $C_m$
here denotes a cyclic group of order $m$. After removing its Sylow
$p$-subgroup the quotient has factors of orders the prime-to-$p$
parts of $a$ and $b$. Their product is cyclic if these two parts
are coprime. In particular $\gcd(a,b)$ a power of two suffices
with $p=2$. The cross pairs are one orbit: any pair with one
vertex in each block can be sent to any other by independently
translating the endpoints. Translating both endpoints by the same
amount would generally give a different partition into orbits.

More generally, on a block of order $m=\prod_q q^{e_q}$ use
the additive group $\prod_{q:e_q>0}\mathbb F_q^{e_q}$, with
$q$ running over primes. If at most one prime has $e_q>1$,
take its Sylow subgroup for $P$. For squarefree $m$ one can
take the trivial subgroup. In either case the quotient is a product
of cyclic groups of mutually coprime orders. For two independent
such blocks a normal Sylow 2-subgroup works if the odd parts of
the two orders are squarefree and coprime to one another. Vertices
fixed individually by these actions cause no change to the group
condition. Every fixed vertex adds one attachment orbit for each
transitive block, while every free pair between two fixed vertices
constitutes one orbit on its own.

\begin{example}[A prime-power block filling the whole graph]
Suppose $n=p^a\ge2$ is a prime power. Label vertices by
$\mathbb F_n$. Maps $x\mapsto ux+v$ with $u\ne0$ are transitive
on ordered pairs of distinct vertices. Indeed prescribed source
and target pairs determine $u$ by the ratio of their differences
and then determine $v$. The normal translations form a $p$-group
and the quotient is the cyclic multiplicative group of the field.
Thus there is one edge orbit. For a nonconstant increasing graph
property invariant under relabelling, the empty graph is rejected
and the complete graph accepted. The signed accepting sum is $-1$.
This recovers the prime-power theorem of \cite{FKSS}. In particular
it permits the order-four case without exceptions in a block
construction.
\end{example}

\begin{example}[A count at the root and after a prefix]
For $n\ge4$ consider the increasing property of having at least
two edges. The trivial group at the root gives signed rejecting
sum $1-\binom n2$ from the empty set and the singletons.
The theorem yields $\binom n2-1$ inputs of each answer using all
queries. A tree reading edges in a prescribed order can stop
when it has found two edges or all but one pairs have tested absent.
It reaches the last query exactly when one of the previous
$\binom n2-1$ answers was positive, attaining the bound.
If the first pair is instead prescribed absent, the residual
count with the trivial group gives $\binom n2-2$ inputs of each
answer. On the positive branch a single further edge suffices
and the bound is one. Adding the two branch bounds recovers the
root estimate.
\end{example}

These examples distinguish two uses of restriction. To obtain a
full-depth statement from a prefix of $t$ answers, those answers
must concern the $t$ queries actually selected on that path.
If one fixes an arbitrary set of $t$ bits before inspecting the
tree, the residual bound alone generally gives only $M-t$ queries
in the original tree. The graph constructions below account for
the possible incidence patterns of the queried pairs for exactly
this reason.

\section{Regular actions and the geometry of their components}
\label{sec:actions}

The fixed-point test reduces a query lower bound to a calculation
with edge orbits. For a spanning witness we usually need all
vertices of a block to lie on a single path. For a shorter witness
we need to know how many vertices can be taken from a component
without using any vertex twice.

All groups in this section are finite abelian and written additively.
Given $u=\prod_p p^{e_p}$, put
\[
              D(u)=\prod_{p\mid u}(\mathbb F_p^{e_p},+).
\]
Use the trivial group at $u=1$. The point of this choice is that
the subgroup lattice has nonzero M\"obius number even when $u$
is divisible by squares. By contrast, the cyclic group of the same
order can have zero M\"obius number. We shall sometimes deliberately
use the cyclic group, where it is the number of subgroups of
\emph{each} order that matters.

\begin{lemma}[Groups for the fixed-point test]\label{lem:groups}
Each of the following groups has a normal subgroup of prime-power
order, allowing the trivial subgroup, with cyclic quotient.
\begin{enumerate}
\item $D(u)$ when at most one prime has exponent at least two in $u$.
\item $D(a)\times D(b)$ when neither $a$ nor $b$ is divisible by
an odd prime square and their odd parts are coprime.
\item $\mathbb Z/a\mathbb Z\times\mathbb Z/b\mathbb Z$ when
$\gcd(a,b)$ is a power of one prime or is one.
\item A product of cyclic groups of prime orders if at most one
prime occurs more than once among the orders.
\end{enumerate}
\end{lemma}
\begin{proof}
For an abelian group the primary components are normal. If all of
them except possibly the $p$-component are cyclic, quotient by the
$p$-component. The remaining cyclic factors have pairwise coprime
orders and hence cyclic product. If all components are cyclic one
may take the subgroup to be trivial. In the first case the unique
possible exception is the repeated prime. In the second case each
odd primary component has order one or the prime itself, so the
exception can only be two. In the third case only a prime common
to both orders can give two nontrivial factors at that prime. The
last case follows directly.
\end{proof}

The odd part of a positive integer is its largest odd divisor.
In the second case of the lemma the 2-parts can be large and may
occur on both sides of a decomposition.

\subsection{Orbit coordinates}
Identify a block with an abelian group $D$ acting by translation.
The orbit of $\{x,x+d\}$ for $d\ne0$ consists of all pairs
$\{y,y+d\}$ with $y\in D$. Translation and interchange of the
two endpoints show that two differences give the same orbit
exactly when they are equal up to sign. Put
\[
 \mathcal D(D)=\{\{d,-d\}:0\ne d\in D\}.
\]
An element of order two contributes a singleton difference class,
which still gives one edge orbit. Choosing classes $S\subseteq
\mathcal D(D)$ specifies a simple undirected Cayley graph. The
number of chosen orbits is $|S|$, even when an orbit has only half
as many edges as most other orbits.

For independent actions on two blocks $A,B$ there is a single
cross orbit consisting of all $|A||B|$ pairs. A diagonal action on
two blocks of the same size would generally leave several cross
orbits. A fixed outside vertex has one attachment orbit to each
block, and a pair of fixed vertices is a singleton orbit if it is
free. Prescribed absent pairs will always have both endpoints
fixed in these actions.

\begin{lemma}[Paths and cycles in a component]\label{lem:abelian}
Let $H$ be the subgroup generated by the differences in $S$.
The connected components are precisely the cosets of $H$.
Each has a spanning path, and for $|H|\ge3$ each has a spanning
cycle. Any number of vertices from one to $|H|$ can be taken
consecutively along a path, with any prescribed starting vertex
in that component.
\end{lemma}
\begin{proof}
Every walk changes a vertex by a sum of selected differences with
signs. Conversely such a sum can be followed by a walk. This proves
the coset description. It suffices to construct a cycle in $H$,
since it translates to each component. If a selected difference
has order at least three, its cyclic subgroup has the obvious
spanning cycle. If all differences are involutions and $|H|\ge3$,
two distinct ones give a square on their subgroup.

Suppose a subgroup $K$ already has a spanning cycle and some
selected $d$ is outside $K$. If $s$ is the order of $d+K$ in the
quotient, the larger subgroup generated by $K$ and $d$ consists of
$K,K+d,\ldots,K+(s-1)d$. Translate the cycle to each coset.
To splice consecutive cosets, delete an edge $xy$ on the last
coset already used and its translate $(x+d)(y+d)$ in the next
one. Insert $x(x+d)$ and $y(y+d)$. The two remaining paths
form one cycle with these new edges. The last coset now retains
all but one edge of its original cycle, so another splice can
be performed. Iterating over generators proves the cycle assertion.

A cycle can be cut into a path. For groups of order one and two
the path assertion is immediate. Translating within the component
places the starting vertex at any prescribed position, and taking
an initial segment gives all shorter paths.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.95cm,y=.8cm]
\foreach \x in {0,6.6}{
 \begin{scope}[shift={(\x,0)}]
 \draw[ink,thick] (1.4,2)--(0,2)--(0,0)--(1.4,0);
 \draw[ink,thick] (3,2)--(4.4,2)--(4.4,0)--(3,0);
 \foreach \i in {0,1.4,3,4.4}{
  \foreach \j in {0,2}{\fill[ink] (\i,\j) circle(2pt);}
 }
 \end{scope}}
\draw[sea,very thick] (1.4,0)--(1.4,2) (3,0)--(3,2);
\draw[sea,very thick] (8,0)--(9.6,0) (8,2)--(9.6,2);
\draw[ink,->,thick] (4.8,1)--(6.1,1);
\node at (2.2,-.65) {Two translated cycles};
\node at (8.8,-.65) {One cycle};
\end{tikzpicture}
\caption{The two deleted edges on the left correspond under
translation. On the right the new edges join corresponding
endpoints. The second square is drawn reflected.}
\end{figure}

The spanning cycle assertion is classical for connected abelian
Cayley graphs \cite{GCayley}. We include the construction to
isolate the weaker path information needed later. A spanning
cycle alone does not guarantee even a single shorter cycle.

\subsection{How many orbit choices generate a subgroup?}

For subgroups $U\le V$ let $\mu(U,V)$ be the M\"obius
function of their inclusion poset. Thus $\mu(U,U)=1$ and
$\sum_{U\le W\le V}\mu(U,W)=0$ for $U<V$. We use the
subgroup inversion of Hall and the incidence algebra formalism
of Rota \cite{GHall,GRota}. Here all the numbers needed can be
obtained from the defining recurrence.

\begin{lemma}[Signed generation]\label{lem:mobius}
Sum $(-1)^{|S|}$ over the sets of difference classes generating
a given $H\le D$. The result is $\mu(0,H)$. If $H$ is cyclic
of order $v$ this is the number-theoretic $\mu(v)$. For
$H\simeq D(v)$ it is
\[
                 \prod_{p^{e}\parallel v}(-1)^e p^{\binom e2}.
\]
The empty product is one.
\end{lemma}
\begin{proof}
Sum the proposed signed counts over all subgroups of $H$. This
counts once each subset of $\mathcal D(H)$ with its sign.
For $H=0$ there is just the empty set. Otherwise toggling one
difference class pairs the subsets with opposite signs. This is
the defining recurrence, and for cyclic groups it is precisely the
divisor recurrence.

Every subgroup splits over its primary parts, since projection
onto any one of these is multiplication by an integer chosen by
the Chinese remainder theorem. On a product of posets the product
of the M\"obius functions satisfies the recurrence by factoring the
sum. It therefore remains to consider a vector space of dimension
$d$ over $\mathbb F_p$. Write $G_p(d,i)$ for the number of
$i$-subspaces and set it to zero for out-of-range indices.
Projection along a fixed line gives
\[
 G_p(d,i)=p^iG_p(d-1,i)+G_p(d-1,i-1).
\]
The second term counts subspaces containing the line. The others
are graphs of arbitrary linear maps from a projected $i$-space
to the line. Hence for $d\ge1$ and $0\le u\le d$,
\begin{equation}\label{eq:partial}
 \sum_{i=0}^u G_p(d,i)(-1)^i p^{\binom i2}
     =(-1)^u p^{\binom{u+1}2}G_p(d-1,u).
\end{equation}
Indeed the second term at $i$ cancels the first at $i-1$.
At $u=d$ this gives zero, proving the formula by induction on $d$.
\end{proof}

\begin{corollary}[Truncating the dimension]\label{cor:trunc}
In $D(v)$ prescribe the full odd component of a generated subgroup.
If $2^d\parallel v$, $d>0$, restrict the dimension of its
$2$-component to any nonempty proper initial or final interval
of $\{0,\ldots,d\}$. The signed sum over the allowed choices
is nonzero.
\end{corollary}
\begin{proof}
Factor off the nonzero M\"obius number of the odd component.
Equation~\eqref{eq:partial} at $p=2$ gives the assertion for
initial intervals, and subtraction from the full sum gives it for
final intervals.
\end{proof}

For example, the total weight of all index-two subgroups divided
by the weight of the whole group, when $d>0$, is
\[
 (2^d-1)\frac{(-1)^{d-1}2^{\binom{d-1}2}}
                   {(-1)^d2^{\binom d2}}
                 =-2+2^{1-d}.
\]
The factor $2^d-1$ counts the kernels of nonzero binary linear
forms. When $d=1$ the two levels cancel exactly. When $d=3$
the four successive weights before multiplication by the odd
factor are $1,-7,14,-8$. In particular admitting all but the
top dimension gives $8$, and admitting the last two gives $6$.
Connectivity by itself would give $-8$. The distinction between
these sums will matter for lower bounds on the longest cycle.

\section{Exact even lengths in a cyclic action}\label{sec:evenlength}

The difference between a prescribed cycle length and an interval
of lengths is already visible on the vertex set $\mathbb Z/n\mathbb Z$.
One cyclic orbit of edges can form a spanning cycle with no shorter
cycle. We will count exactly these exceptions. They contribute with
a common sign and, for every even length strictly below the order,
they give an obstruction at the root of the decision tree.

For the remainder of this discussion let $\mathcal L$ be a nonempty
subset of $\{3,\ldots,n\}$. A graph is accepted if it contains a
simple cycle with length in $\mathcal L$. We never require the
cycle to be induced. Set $h=\min\mathcal L$. We will use a singleton
list first and return to the effect of adding lengths later.

\subsection{Components and valency}

Consider a cyclic block of $D$ vertices. A choice of internal
edge orbits under translations is a collection of pairs
$\{s,-s\}$ of nonzero differences. An element of order two gives
a singleton difference set and still counts as one orbit.
The sign is $(-1)^j$ when $j$ orbits are selected, irrespective
of how many original edges they contain. Write $\mu$ for the
arithmetic M\"obius function and $\varphi$ for Euler's totient.

The differences generate a subgroup of some order $d\mid D$,
and the components are its cosets. By Lemma~\ref{lem:mobius}
the sum of the signs of the selections giving this $d$ is $\mu(d)$.
This includes the all-absent selection at $d=1$. Each component
is a connected Cayley graph on a cyclic group of order $d$.
The valency of every component is the number of distinct nonzero
differences selected, counting both signs when they differ.

\begin{lemma}\label{lem:degree-two}
For $d\ge3$ the components of order $d$ have valency at least two.
The signed sum of selections giving order $d$ and valency exactly
two is $-\varphi(d)/2$. For each such selection the available cycle
lengths in the whole block form the singleton $\{d\}$.
\end{lemma}
\begin{proof}
A connected graph of valency at most one has order at most two.
There is at most one nonzero involution in the cyclic group.
Consequently a symmetric set of two nonzero differences is a
single pair $\{s,-s\}$ with $s\ne -s$. To generate the subgroup
of order $d$ the element $s$ must be one of its $\varphi(d)$
generators. Each opposite pair occurs twice in this count and
selects one edge orbit. The graph is a disjoint union of
$d$-cycles, proving all three assertions.
\end{proof}

We need the following published theorem. For the background on
circulants see Bogdanowicz \cite{LBog}. We use the abelian version
since one later calculation takes place on a noncyclic group.

\begin{theorem}[Alspach, Bendit and Maitland {\cite{LABM}}]
\label{thm:even-cayley}
A connected Cayley graph on a finite abelian group, of valency
at least three, contains a cycle of every even length between four
and its order, inclusive when the order is even.
\end{theorem}

The cited result gives even the edge version. We use only the
existence of a cycle. We apply it to the subgroup generated by the
differences, with the selected differences as connection set.
This subgroup may be proper in the ambient translation group.
A cycle of length greater than $d$ cannot be assembled by visiting
different cosets when the graph has no edges between cosets.

\subsection{The even-length formula}

\begin{theorem}\label{thm:even}
For $4\le h<n$ even, the signed accepting sum of the cyclic action
on all $n$ vertices for containment of $C_h$ is the positive integer
\begin{equation}\label{eq:even-sum}
 {\bf1}_{h\mid n}\mu(h)+
 \sum_{\substack{d\mid n\\d>h}}
                \left(\mu(d)+\frac{\varphi(d)}2\right).
\end{equation}
Every correct deterministic tree has at least this many full-depth
inputs of each answer. In particular $C_h$ containment is evasive.
\end{theorem}
\begin{proof}
When $d<h$ there is no accepted selection. When $d=h$ every
selection of component size $d$ is accepted, by
Lemma~\ref{lem:degree-two} and Theorem~\ref{thm:even-cayley}.
For $d>h$ just the valency-two selections fail, so we subtract
their negative signed sum from $\mu(d)$. This proves the formula.

For completeness the totient estimates used to sign the result
can be seen from $\varphi(\prod p^{e_p})=\prod p^{e_p-1}(p-1)$.
Among integers $d\ge5$ the only one with $\varphi(d)=2$ is $6$,
and the only ones with $\varphi(d)=4$ are $5,8,10,12$. Indeed an
odd prime factor must be three or five, neither can occur squared,
and the product formula restricts the exponent of two. The corresponding
values of $\mu(d)+\varphi(d)/2$ at $d=5,6,8,10,12$ are
$1,2,2,3,2$, respectively. For every other $d\ge5$ the expression
is at least two, since the totient is even and at least six.
Thus the sum over larger divisors has a strictly positive term
at $n$. If the first term is negative, $h$ is a proper divisor
of $n$, hence $n\ge2h\ge8$. The term at $n$ is then at least
two and absorbs the loss of one. Apply Theorem~\ref{thm:fixed}
with the cyclic group itself as quotient.
\end{proof}

The gain from an exact length can be large. At an odd prime order
$n\ge5$, every even $h$ in the stated range gives the same value
$(n-3)/2$. At order twelve and $h=4$ the contributions at
$4,6,12$ are $0,2,2$, respectively. In particular it is essential
to include disconnected graphs. At the other endpoint $h=n$
the formula would retain only $\mu(n)$, which can be zero. The
spanning case requires another argument.

\begin{example}[The two kinds of connectivity]
On $\mathbb Z/12\mathbb Z$, the sole difference pair $\{\pm2\}$
gives two cycles of length six. Adding $\{\pm4\}$ keeps the
components unchanged but supplies all even lengths through six
in each component. Instead adding $\{\pm3\}$ to $\{\pm2\}$
connects all twelve vertices. The first addition illustrates the
valency correction in \eqref{eq:even-sum}, the second the passage
to a new subgroup. The calculation counts the choices of
difference pairs before applying either connectivity test.
\end{example}

\section{Odd lengths and the complete cut}\label{sec:oddlength}

A nonbipartite circulant need not contain the particular short
odd cycle being tested. A different group avoids the need to
determine odd girth. Split the vertices into blocks $A,B$ of
respective sizes $a,b$, with $a+b=n$, and act by independent
cyclic translations. There is one orbit of cross edges. Its two
states separate the problem into a disjoint union and a complete
join. Write $h=2q+1$ with $q\ge1$.

\begin{lemma}[Cut criterion]\label{lem:cut}
Suppose $\min\mathcal L=2q+1$ and
\begin{equation}\label{eq:cut}
 a,b\ge q+1,\qquad b<h,\qquad
 \gcd(a,b)=1\ \text{or a prime power}.
\end{equation}
Suppose also that $\mathcal L$ contains no even length at most
$2\min(a,b)$. Here $h=2q+1$. The signed accepting sum for the two-block action
is one, so the property is evasive.
\end{lemma}
\begin{proof}
If the common divisor is a power of a prime $p$, factor out the
Sylow $p$-subgroup of the direct product of the two cyclic groups.
The remaining factors have coprime orders and their product is
cyclic. For coprime $a,b$ no factoring is needed. Thus the action
satisfies Theorem~\ref{thm:fixed}.

When the cross orbit is absent, no cycle can meet both blocks.
Since $b<h$, acceptance is independent of the edges inside $B$.
This block has an internal edge orbit since $b\ge2$, and toggling
one such orbit pairs terms with opposite signs.

Now select the cross orbit. If no internal edge occurs, the graph
is complete bipartite. Its cycles have even length at most
$2\min(a,b)$ and are all excluded. Conversely take any internal
edge, say $u_0u_1$ in $A$. Choose $q-1$ further vertices
$u_2,\ldots,u_q$ of $A$ and $q$ vertices $v_1,\ldots,v_q$ of
$B$. The edge followed by an alternating path from $u_1$ back to
$u_0$ through these vertices gives a cycle of length $2q+1$.
For $q=1$ the return path is $u_1v_1u_0$. Interchanging the two
blocks covers an internal edge in $B$ as well. The sum of the
signs over nonempty internal selections is $-1$, obtained by
removing the empty selection from a sum of zero. The selected
cross orbit contributes a second minus sign.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.36cm,y=1.05cm]
\foreach \i in {0,...,3}{
 \fill[ink] (\i,2) circle(2.5pt);
 \node[above] at (\i,2) {$u_{\i}$};
}
\foreach \i in {1,...,3}{
 \fill[ink] (\i-.5,0) circle(2.5pt);
 \node[below] at (\i-.5,0) {$v_{\i}$};
}
\draw[thick,sea] (1,2)--(.5,0)--(2,2)--(1.5,0)--(3,2)--(2.5,0)--(0,2);
\draw[very thick,ink] (0,2)--(1,2);
\fill[ink] (3.5,0) circle (2.5pt);
\node[below] at (3.5,0) {unused};
\end{tikzpicture}
\caption{A seven-cycle at a complete cut. Only the edge $u_0u_1$
is internal. The extra vertex on the lower side allows the roles
of the blocks to be interchanged if the chosen internal edge is
there. The other available cross edges are omitted.}
\label{fig:cut}
\end{figure}

\begin{theorem}\label{thm:odd}
Let $3\le h\le n-2$ be odd. Containment of $C_h$ is evasive.
The same proof allows any additional odd lengths larger than $h$.
\end{theorem}
\begin{proof}
We give explicit choices for \eqref{eq:cut}. If $n\ge3q+1$,
let $b$ be the least power of two strictly larger than $q$.
Then $q+1\le b\le2q<h$ and $a=n-b\ge q+1$.
The common divisor divides a power of two.

If $2q+3\le n<3q+1$ and $n$ is odd, set
$b=(n-1)/2$ and $a=b+1$. The lower bound on $n$ gives
$b\ge q+1$, and the upper bound gives $b<h$. If $n$ is even
in the same interval, set $b=n/2-1$, $a=b+2$. In this case
$n\ge2q+4$ gives $b\ge q+1$, and again $b<h$. The common divisor
divides one or two respectively. Apply Lemma~\ref{lem:cut}.
\end{proof}

\begin{theorem}\label{thm:oddfamily}
For any nonempty set of odd integers in $\{3,\ldots,n\}$,
detecting a cycle whose length belongs to that set is evasive.
\end{theorem}
\begin{proof}
Use Theorem~\ref{thm:odd} if the least length leaves at least
two vertices. If it leaves zero or one, no larger odd length fits
and the test is a singleton. Theorems~\ref{thm:ham} and
\ref{thm:near} below give these two cases.
\end{proof}

\subsection{Some mixed lists at a cut}
If $n\ge2q+3$ and $\gcd(n,q+1)$ is one or a prime power,
take $b=q+1$. Every subset of lengths with minimum $2q+1$
that omits $2q+2$ satisfies Lemma~\ref{lem:cut}. There is no
restriction on which of the remaining lengths are present.
Even without a common-divisor condition, the choice of $b$ in
Theorem~\ref{thm:odd} works for lists with no even entry up to
$2b$. For instance every list containing three and omitting four
is covered at $n\ge5$. These assertions do not follow merely from
the evasiveness of a single member of the list. An OR of two
evasive predicates need not inherit their worst-case depths.

It is also useful to see the effect of the first excluded even
length. If $2q+2$ is allowed, the complete cut in
\eqref{eq:cut} already supplies an accepted cycle before any internal
edge is selected. The cross-present sum now vanishes by a free
internal toggle. The next argument uses precisely the availability
of this short even cycle.

\section{Mixed lists and prescribed omissions near the order}
\label{sec:lists}

Suppose that the shortest allowed length $h$ is even, or that it
is odd and $h+1$ is also allowed. In formulas, write
\begin{equation}\label{eq:short-even}
              e=2\lceil h/2\rceil,\qquad e\in\mathcal L.
\end{equation}
These hypotheses control what happens in components of valency at
least three. A missing length near the order can then supply a
large signed contribution from components of valency two.
The list may contain many other lengths, with no interval or
parity requirement on those additional entries.

\begin{theorem}[An omitted length among the last three]
\label{thm:topthree}
Assume \eqref{eq:short-even}. If some
$D\in\{n,n-1,n-2\}$ satisfies $D>h$ and $D\notin\mathcal L$,
then deciding containment of a cycle of a length in $\mathcal L$
is evasive.
\end{theorem}

In particular, if $h$ is even and $n\notin\mathcal L$, there is
no further restriction. This covers all nonempty lists of even
lengths on an odd order. The statement also covers many lists
containing the spanning length. For example, on an even order
$n\ge6$ any list of even lengths containing $n$ and some shorter
length is covered by the omission of $n-1$. Together with the
spanning theorem below this gives the following consequence.

\begin{corollary}\label{cor:evenlist}
For every nonempty list consisting only of even lengths between
four and $n$, the associated property is evasive.
\end{corollary}
\begin{proof}
If the minimum equals $n$ use Theorem~\ref{thm:ham}. Otherwise
use $D=n$ if $n$ is absent, and $D=n-1$ if $n$ is present.
In the latter case $n$ is even and $h\le n-2$.
\end{proof}

\subsection{Internal and external contributions}

To prove the theorem put $r=n-D$, so $r=0,1$ or $2$. Use cyclic
translations on the $D$ vertices, with the other $r$ vertices
fixed individually. At $r=2$ we work after the first query, which
we answer negatively, taking its endpoints as the fixed vertices.
Thus no edge among the fixed vertices can occur. At $r=0,1$ we
work at the root. In each case the group qualifies for
Theorem~\ref{thm:fixed}. Each fixed vertex has one orbit of edges
to the entire block, which we call an attachment. There is no
other outside choice.

Consider first an internal selection giving components of order
$d\ge h$. If $d=h$ the components have a spanning cycle by
Lemma~\ref{lem:abelian}, including when $h$ is odd. If $d>h$ and
the valency is at least three, then $d\ge e$, so
Theorem~\ref{thm:even-cayley} supplies length $e$. Thus the only
internally rejected selections at such $d$ have valency two and
$d\notin\mathcal L$. Their total signed contribution at that
$d$ is $-\varphi(d)/2$.

When $r\ge1$, an internal witness makes every attachment free and
hence cancels. For the exceptional rejected selections at $d\ge h$,
any one attachment supplies a cycle of length $h$ by joining
both ends of a path on $h-1$ vertices to the fixed vertex. Such a
path exists in any one component. Therefore the accepting sum over
attachments is $-1$ for each exceptional selection. The two minus
signs combine. Define the common correction
\begin{equation}\label{eq:gain}
             W(D)=\sum_{\substack{d\mid D,\ d\ge h\\
                               d\notin\mathcal L}}
                               \frac{\varphi(d)}2 .
\end{equation}
When $r=0$ the same correction arises by subtracting the rejected
selections from all internal ones. In all three cases
$W(D)\ge\varphi(D)/2$. The condition $D>h$ with $e$ allowed and
$D$ omitted implies $D\ge5$.

For $d<h$ there is no internal witness. If $d=h-1$ any single
attachment supplies length $h$ by closing a spanning path of
one component. Its sum over attachments is $-1$ whenever $r\ge1$.
If $d<h-1$, a single fixed vertex cannot help, since deleting it
from a cycle would leave a path of at most $d$ vertices.

With two attached vertices a cycle using both leaves two nonempty
paths in the block after deleting those vertices. Nonemptiness uses
the prescribed missing pair. Each path uses at most $d$ vertices.
Conversely, for $d\le h-2$ there are at least two components since
$d<D$. If $h\ge4$ and $2d\ge h-2$, split $h-2$ into two positive
integers each at most $d$. Take paths of these orders in different
components and join them cyclically by the two fixed vertices.
For $h=3$ and $d\le h-2$ we have $d=1$, and two isolated block
vertices and the two fixed vertices form a four-cycle. This is
accepted precisely as needed since $e=4$ is allowed. Thus with
$d\le h-2$ the two-attachment case contributes its positive sign
exactly when $2d\ge h-2$.

\begin{proposition}\label{prop:threeforms}
Under the assumptions of Theorem~\ref{thm:topthree}, the accepting
sum for this action is $W(D)+R_r(D,h)$, where
\begin{align*}
 R_0(D,h)&=\sum_{\substack{d\mid D\\d\ge h}}\mu(d),\\
 R_1(D,h)&=-{\bf1}_{h-1\mid D}\mu(h-1),\\
 R_2(D,h)&=-{\bf1}_{h-1\mid D}\mu(h-1)+
 \sum_{\substack{d\mid D\\(h-2)/2\le d\le h-2}}\mu(d).
\end{align*}
\end{proposition}
\begin{proof}
The calculation for $d\ge h$ gives $W(D)$ and, when $r=0$,
the full sum of $\mu(d)$ over these divisors. For $d<h$ the
attachment calculations depend only on $d$, so they multiply the
signed sum $\mu(d)$ of internal choices. The negative contribution
at $d=h-1$ and the positive attachment sign on the indicated interval
give the remaining two formulas.
\end{proof}

\subsection{Controlling the divisor sums}

Write $\omega=\omega(D)$ for the number of distinct primes dividing
$D$. Exactly $2^{\omega-1}$ divisors have negative M\"obius value.
This follows by toggling one chosen prime in the set of squarefree
divisors, which pairs the two signs. Hence
\[
 R_0\ge-2^{\omega-1},\qquad R_1\ge-1,\qquad
 R_2\ge-2^{\omega-1}-1.
\]
In particular $W(D)+R_r>0$ for every $r$ if
$\varphi(D)>2^\omega+2$.

For $D\ge5$, the integers failing this strict inequality are
\[
          5,\ 6,\ 8,\ 10,\ 12,\ 14,\ 18,\ 30.
\]
Indeed for a prime power the totient can be at most four,
leaving $5,8$. With two primes the bound is six. Two odd primes
already give at least eight, so we must have $D=2^u p^v$ for
an odd prime $p$, with $u,v\ge1$. The inequality
$2^{u-1}p^{v-1}(p-1)\le6$ gives $6,12,18$ for $p=3$, $10$
for $p=5$, and $14$ for $p=7$. With three primes the bound is
ten. The first three primes give totient eight, the next possible
triple gives at least twelve and any repeat at least sixteen.
With four primes the minimum is $48>18$ and each new prime
multiplies the minimum by more than two.

For $r=0$, the negative term at $d=2$ is excluded for all the
even entries of this list. Each has $\varphi(D)/2\ge2^{\omega-1}$
except $D=6$, where $R_0$ is nonnegative since the summand at
six is positive and at most the summand at three can be negative.
For $D=5$ we have $R_0\ge-1$ and $\varphi(D)/2=2$.
For $r=1$, all entries other than six have $\varphi(D)/2\ge2$.
At $D=6$ we have $h=3$ or $4$ and $R_1=1$ in either case.

For $r=2$ the table gives the values in increasing order of $h$
starting at three and continuing as long as $e<D$. For the last
row only the minimum is given.
\[
\begin{array}{c|c|l}
D&\varphi(D)/2 & R_2(D,h)\\ \hline
5 & 2 & 1,1\\
6 & 1 & 2,1\\
8 & 2 & 2,0,-1,-1\\
10 & 2 & 2,0,-1,0,-1,-1\\
12 & 2 & 2,1,-2,-2,-2,0,1,1\\
14 & 3 & 2,0,-1,-1,0,1,-1,-1,-1,-1\\
18 & 3 & 2,1,-2,-2,-2,0,1,1,1,1,1,1,0,0\\
30 & 4 & \min R_2=-3
\end{array}
\]
To obtain the entries, each divisor $d$ contributes $-\mu(d)$ at
$h=d+1$ and $\mu(d)$ on $d+2\le h\le2d+2$, with zero elsewhere.
For example, in the row for twelve the only nonzero weights
come from $1,2,3,6$. At thirty the interval in
Proposition~\ref{prop:threeforms} excludes thirty and can contain
at most two of $2,3,5$ because its endpoints have ratio two.
The isolated summand costs at most one more, and the lower bound
is reached at $h=7$.

Thus positivity follows except possibly when $D=12$, $r=2$
and $h\in\{5,6,7\}$. In this case a different choice of group
removes the issue entirely.

\subsection{A noncyclic calculation at order fourteen}

Keep the two endpoints of the absent first edge fixed, and act
regularly on the other twelve vertices by
\[
           V=(\mathbb Z/2\mathbb Z)^2\times\mathbb Z/3\mathbb Z .
\]
The normal subgroup of order four has cyclic quotient of order
three, so Theorem~\ref{thm:fixed} applies. The two attachment
orbits are unchanged. Let $M_d$ be the signed sum of internal
choices whose differences generate a subgroup of order $d$.
Lemma~\ref{lem:mobius} gives
\[
 \begin{array}{c|rrrrrr}
 d & 1&2&3&4&6&12\\ \hline
 M_d &1&-3&-1&2&3&-2.
 \end{array}
\]
Indeed in the plane over the field of two elements there are
three lines of weight $-1$ each, and the whole plane has weight
$-(1-3)=2$. Every subgroup splits into its projections to the two
factors, as multiplication by three and by four recovers the two
projections separately. Taking the full factor of order three
reverses each sign by the product rule for M\"obius functions,
which also follows by summing the products over subgroups in
the two factors separately.

Every connected internal graph of order twelve here has valency
at least three. A symmetric difference set of size two would
consist of an opposite pair generating a cyclic subgroup, or two
involutions generating a group of order at most four. Thus the
order-twelve selections supply $e$ by
Theorem~\ref{thm:even-cayley}. The only other possible component
order at least $h$ is six for $h=5$ or $6$, in which case six is
allowed and a spanning cycle suffices. All of these terms cancel
by the freedom to toggle one attachment.

For $d<h$ the path constructions with the two attachments use
only component order and existence of spanning paths. Hence we
obtain exactly the formula for $R_2$ with $M_d$ in place of
$\mu(d)$, setting $M_d=0$ for nondivisors. The answers are
\[
\begin{array}{c|r|r}
 h &\text{contributions}&\text{sum}\\ \hline
 5 & M_2+M_3-M_4 & -6\\
 6 & M_2+M_3+M_4 & -2\\
 7 & M_3+M_4-M_6 & -2 .
\end{array}
\]
All three are nonzero, as required.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:topthree}]
For $r=0,1$ the positive sum at the root suffices. For $r=2$
either the cyclic calculation gives a positive sum after a negative
first answer, or the order-fourteen calculation gives a negative
sum there. Since the endpoints may be chosen after seeing the
first query, Theorem~\ref{thm:fixed} forces full depth for the
original tree in each case.
\end{proof}

\begin{example}
Take $n=14$ and $\mathcal L=\{5,6,7,13,14\}$. The cyclic
calculation with $D=12$ gives $W(12)=2$, since six is allowed,
and $R_2(12,5)=-2$. The action of $V$ gives $-6$ at the same
prefix. The example shows why the choice of a regular group
can matter even if the vertex orbits, the attachment orbits
and the query answered at the prefix all stay the same.
\end{example}

\section{Partitions compatible with the group action}\label{sec:partition}

There are two different arithmetic requirements. To obtain results
at \emph{every} order we need a small explicit cutoff, but can be
quite flexible about the relative sizes of the blocks. For the
uniform results at large orders we need to position the sizes
accurately and control the powers of two dividing them.

\subsection{An explicit two-part decomposition}

\begin{lemma}\label{lem:sizes}
For every integer $N\ge90$ one can write $N=a+b$ with
\[
                     a>b+4,\qquad b>4,
\]
such that the odd parts of $a,b$ are squarefree and coprime.
\end{lemma}
\begin{proof}
Count ordered choices $1\le b<N$, with $a=N-b$. More than
thirteen choices meeting the arithmetic conditions suffice.
At most eight choices have $\min(a,b)\le4$, and at most five
have $|a-b|\le4$. The conditions are symmetric, so we may then
put the larger part first.

Let $p_1,\ldots,p_k$ be the distinct odd primes dividing $N$,
and let $\lambda=\prod_i(1-1/p_i)$. Excluding multiples of
these primes from $b$ leaves at least $N\lambda-1$ choices,
by periodicity on $1,\ldots,N$. For these choices neither part
is divisible by a $p_i$, and no odd prime can divide both.
For every other odd prime $p$, we remove at most $2N/p^2$
choices for a square dividing either part, by reflection. Since
\[
       2\sum_{\substack{j\ge3\\j\ {\rm odd}}}j^{-2}
                     =\pi^2/4-2<0.47,
\]
we retain at least
\begin{equation}\label{eq:finite-sieve}
               N\left(\lambda+2\sum_i p_i^{-2}-0.47\right)-1.
\end{equation}
Here and below terminating decimals denote exact rational numbers.

The estimate $\lambda\ge1-\sum_i p_i^{-1}$ together with
$2x^2-x\ge-1/8$ gives the lower bound $(0.53-k/8)N-1$.
For $k\le3$ and $N\ge91$ this exceeds thirteen, and $N=90$
has only two distinct odd prime factors. For $k=4$ we have
$N\ge3\cdot5\cdot7\cdot11=1155$, so $0.03N-1$ suffices.
For $k=5$ and $3\mid N$ we have
\[
 \lambda\ge\frac23\frac45\frac67\frac{10}{11}\frac{12}{13}>0.38,
 \qquad 2\sum_i p_i^{-2}\ge2/9.
\]
If $k=5$ and $3\nmid N$ we have instead
$\lambda\ge(4/5)(6/7)(10/11)(12/13)(16/17)>0.53$.
In both cases \eqref{eq:finite-sieve} suffices.

For $k\ge6$ retain the coprimality condition while excluding
squares. If $p$ is an odd prime not dividing $N$, inclusion
and exclusion over the $p_i$ bounds the number of remaining
multiples of $p^2$ before any square exclusions by
\[
             \frac{N\lambda}{p^2}+2^k.
\]
Indeed each of the $2^k$ divisibility counts differs from its
length estimate by at most one. Reflect to count $p^2\mid a$.
At most $\sqrt N/2$ odd primes need to be considered. Thus we
retain at least
\[
                   0.53N\lambda-1-2^k\sqrt N .
\]
Now
\[
 \frac{\sqrt N\lambda}{2^k}\ \ge\
     \prod_i\frac{p_i-1}{2\sqrt{p_i}}
 \ \ge\ \frac{1440}{\sqrt{255255}}>\frac52 .
\]
The factors increase with the prime and exceed one from seven
onward, so the six least odd primes minimize the product for
$k\ge6$. The count exceeds $0.325\cdot2^k\sqrt N-1>13$.
\end{proof}

The cost of insisting on odd squarefreeness can be seen at
$N=90$. The split $50+40$ has a common odd prime and the first
part contains its square. The split $49+41$ repairs coprimality
but still fails at seven. The split $53+37$ meets all requirements.
At $N=92$ the split $56+36$ fails because $9\mid36$, whereas $55+37$ works. We allow repeated factors of two
throughout, including a common power of two.

\subsection{A sieve in a prescribed interval}

\begin{lemma}\label{lem:density}
Fix a constant $C>0$. For all sufficiently large $n$ let $1\le
N\le n$ and let $I\subset (0,N)$ be an interval of length at
least $n/(\log n)^3$. Specify one residue class modulo a power of
two $Q\le C\log n$. There are at least $n^{0.9}$ integers $a$ in
$I$ in that residue class such that $a$ and $b=N-a$ have
coprime squarefree odd parts, neither divisible by an odd prime
at most $R=(\log n)/100$. One can equally well specify the
residue of $b$, or the interval for $b$.
\end{lemma}
\begin{proof}
We use natural logarithms. Put $P(x)=\prod_{p\le x}p$ over
primes. For integers $u\ge1$, $P(u)\le4^u$. For the induction,
$u=1,2$ are direct and an even $u>2$ adds no prime. At $2j+1$
every prime in the interval $(j+1,2j+1]$, divides $\binom{2j+1}j$. The binomial coefficient
is at most $4^j$ since there are two equal central coefficients.
Multiply by $P(j+1)\le4^{j+1}$.

For each odd prime $p\le R$ choose a residue other than $0,N$
modulo $p$. This is possible even at three. Combining a single
choice for each prime with the required residue modulo $Q$
gives one progression of step
\[
                  M\le C(\log n)4^{\lceil R\rceil}.
\]
The terms in $I$ have consecutive indices and number
$L\ge n/(M(\log n)^3)-1$. In particular $L/n^{0.9}\to\infty$
uniformly in the data.

For each prime $p>R$ the step is invertible modulo $p^2$.
The exclusions $p^2\mid a$ or $p^2\mid b$ cost in total at most
\[
                  2L\sum_{j>R}j^{-2}+2\sqrt n=o(L),
\]
since both parts are at most $n$. For common odd factors it
remains to exclude primes $p>R$ dividing $N$. There are at most
$\log n/\log R$ of these and each removes at most $L/R+1$
terms. Their total cost divided by $L$ is bounded by
\[
                 \frac{100}{\log R}+\frac{\log n}{L\log R}=o(1).
\]
This leaves the asserted number of choices. Reflection about
$N/2$ interchanges the two parts and sends residue classes to
residue classes.
\end{proof}

There are two uses of the exclusions in the lemma. They give an
admissible product action by Lemma~\ref{lem:groups}. Moreover,
in a block of size $a$ every subgroup missing even one odd factor
has order less than $a/R$. Thus among components of size at least
a fixed positive fraction of $n$, only the dimension at the prime
two can vary once $n$ is sufficiently large. For instance, if
$a$ is odd then every such component is the entire block. If
$a$ is exactly divisible by $2^d$, the candidate sizes are
$a,a/2,\ldots,a/2^d$. This is the link between length constraints
and the partial sums in \eqref{eq:partial}.

\section{Hamiltonian and almost-spanning witnesses}\label{sec:ham}

We first record the endpoint results. They also provide the
ingredients for a range of simultaneous length tests. In this
section a path or cycle has as its order the number of its vertices.
In particular the Hamiltonian path at order two is a single edge.
Nonconsecutive vertices of a path or cycle may be adjacent.

\begin{theorem}\label{thm:ham}
On $n$ vertices, Hamiltonian cycle containment is evasive for all
$n\ge3$, and Hamiltonian path containment is evasive for all $n\ge2$.
\end{theorem}
\begin{theorem}\label{thm:near}
For every $n\ge4$ the test for a cycle on exactly $n-1$ vertices
is evasive.
\end{theorem}

Gao \cite{HGao} established the Hamiltonian property result for
orders $p+1$, $pq$ and $pq+1$ with distinct primes $p,q$ in the
two-prime cases. Our treatment of spanning cycles uses a regular
action when its signed sum is nonzero, and otherwise uses a
decision-tree prefix which depends on the actual queries. We give
a common proof for both parities of the almost-spanning order.

\subsection{What the prefix retains}

Take a correct decision tree and remove repeated queries.
For a prefix of length one we declare the first queried edge absent.
For length two we also declare the next queried edge absent. Denote
the two queried pairs in that case by $e$ and $f$, and let
\[
                 S=e\cup f,\qquad s=|S|\in\{3,4\}.
\]
No assumption is made on the strategy choosing $f$. In particular
it may query the same vertex again. The alternatives $s=3$ and
$s=4$ will have separate calculations giving the same final sign.

For all uses of the two-query prefix below, $n\ge36$ and
the desired cycle order $h$ can be taken at least $2s$.
Choose $h-s$ vertices outside $S$. Place
the $s$ vertices in cyclic order with at least one of the chosen
vertices in every intervening gap. The resulting cycle uses
neither missing pair. The edgeless graph gives a rejecting
completion. To preclude stopping before $f$ is asked, the same
construction after the first answer works with just its two
endpoints. Thus both outcomes are possible at the required node,
regardless of the query labels. Every variable incident with the
other vertices remains free. The groups we use fix $S$ pointwise
and so preserve this branch.

For any such action the signed accepting sum counts
$(-1)^j$ for each accepting choice of $j$ free edge orbits.
The total number of actual edges in a chosen orbit plays no role
in the sign. By Theorem~\ref{thm:fixed} a nonzero sum forces the
full residual depth. Prepending the queries of the prefix gives
a full-depth input for the original tree. The action can be chosen
after reading the prefix and need only preserve that branch.

\subsection{Regular actions at the root}

Write $m(u)=\mu(0,D(u))$. By Lemma~\ref{lem:mobius}, $m(u)\ne0$.
If at most one prime divides $n$ to exponent greater than one,
let $D(n)$ act regularly on all vertices. This is an admissible
action by Lemma~\ref{lem:groups}. The spanning path question on
the invariant graphs is exactly connectivity by
Lemma~\ref{lem:abelian}. At order at least three the same is true
for the spanning cycle question. Consequently each relevant sum
equals $m(n)$, proving Theorem~\ref{thm:ham} in this range.
At $n=2$ this gives the path sum $-1$ as expected.

The remaining orders have two distinct squared prime divisors
and hence satisfy $n\ge36$. We will use two separate blocks on
most of their vertices. Before doing so, it is helpful to see how
one missing pair suffices for many of the almost-spanning cases.

\subsection{One missing pair}

At $n=4,5$ identify the vertices with the finite field of order $n$.
Its affine group is transitive on unordered pairs. The additive
normal subgroup has prime-power order and the multiplicative
quotient is cyclic. The empty graph fails and the complete graph
passes, so the sum is $-1$. For these small fields the assertion
about the cyclic quotient also follows directly from the orders
three and four, with $2$ generating the units modulo five.

Suppose next that $n\ge6$, put $N=n-2$, and assume that at most
one prime occurs in $N$ with exponent greater than one. After one
absent answer, call its endpoints $x,y$. Both outcomes are possible
since a cycle on all vertices except $x$ remains available. Let
$D=D(N)$ act regularly on the other vertices, fixing $x,y$.
There are two attachment variables, one for each of the stars from
$x,y$ to the block. The edge $xy$ is not a variable. Fix an
internal orbit selection and let $c$ count its connected components.
They are translates of one another and have order $N/c$.

\begin{lemma}\label{lem:onehole}
The sum for the test of a cycle of order $N+1$ after the one
negative answer is
\[
            -\mu(0,D)+\sum_{[D:H]=2}\mu(0,H)\ne0 .
\]
\end{lemma}
\begin{proof}
With neither attachment there is no such cycle. With just one
attachment the cycle must cover the whole block and the attached
vertex. Deleting the latter gives a spanning path in the block.
Connectivity is therefore necessary and sufficient, by
Lemma~\ref{lem:abelian}.

With both attachments, connectivity still suffices. If there are
two components, each has size at least two. Choose a spanning path
in each and remove one endpoint from just one of these paths.
The two nonempty paths can be joined into a cycle by placing $x$
in one gap and $y$ in the other. This uses $N-1$ block vertices.
If $c\ge3$, deleting both special vertices from a putative cycle
would leave at most two paths in the block, counting a singleton
as a path. These paths together cover at most $2N/3<N-1$ vertices
because $N\ge4$. Deleting only one special vertex from a cycle
using only that vertex would require connectivity. A cycle avoiding
both is too short.

For $c=1$ the signed sum over attachments is $-1-1+1=-1$.
For $c=2$ it is $+1$ and for larger $c$ it is zero. Applying
Lemma~\ref{lem:mobius} by generated subgroup gives the formula.
An index-two subgroup has its binary dimension reduced by one
and all odd primary dimensions unchanged. Thus each term in the
sum over $H$ has sign opposite to $\mu(0,D)$, which is itself
nonzero. This proves the claim even when there are no index-two
subgroups.
\end{proof}

The restriction $N\ge4$ in this calculation is genuine.
For $N=3$ a block of three singleton components still supplies
two singletons between $x$ and $y$, giving a four-cycle. The
affine action used above avoids the exceptional count.

\section{Two missing pairs and the exact signed sum}
\label{sec:twoholes}

The next computation applies to a set of cycle lengths. This
allows us to separate two issues. The availability of an edge
exchange depends only on the minimum length, while the final
contraction must preserve the ability to realize a specified
integer length.

Let $\mathcal L$ be a nonempty subset of $\{3,\ldots,n\}$.
Write
\[
                   h=\min\mathcal L,\qquad t=n-h .
\]
We consider the test for at least one cycle of a length in
$\mathcal L$. At the two-negative prefix take blocks $A,B$ of
sizes $a,b$ on the remaining vertices, with
\begin{equation}\label{eq:abconditions}
           a+b=n-s,\qquad a>b,\qquad b-t\ge s .
\end{equation}
Assume the odd parts of $a,b$ are coprime and neither has an odd
prime square factor. The action is $D(a)\times D(b)$, by
independent translations on the two blocks and fixing every
vertex of $S$. It is admissible by Lemma~\ref{lem:groups}.
A list of the free orbits is useful.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Location & Variables\\
\midrule
Within either block & One per nonzero difference up to sign\\
Between $A$ and $B$ & One complete rectangle\\
Between $S$ and $A$ & One star per vertex of $S$\\
Between $S$ and $B$ & One star per vertex of $S$\\
Within $S$ & One per pair other than $e,f$\\
\bottomrule
\end{tabular}
\end{center}
Write $X,Y\subseteq S$ for the vertices having the star to
$A,B$ respectively. Denote the signed accepting sums with the
rectangle absent and present by $Z_0,Z_1$, including the negative
sign for the rectangle in $Z_1$. We will determine $Z_0$ exactly.

\subsection{Exchanging disjoint edges while preserving the length}

The elementary two-edge move used here is the tour exchange
familiar from the travelling salesman problem \cite{HCr}.
Its role is to remove dependence on an orbit of graph edges.
Suppose that $u,v$ are neighbours of every vertex of a set $W$
and lie outside $W$. Suppose a cycle uses $uv$ and another edge
$xy$ with both endpoints in $W$. Orient it so that the order is
\[
                       u,v,\ldots,x,y,\ldots,u .
\]
Delete $uv,xy$, join $u$ to $x$ and $v$ to $y$, and reverse
the intervening path. The result is one simple cycle on exactly
the same vertex set. The alternate reconnection may close two
separate cycles, so specifying the order is important.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=.94]
\foreach \z in {0,6.3}{
 \begin{scope}[shift={(\z,0)}]
 \draw[thick,ink] (0,0) to[bend left=20] (0,2);
 \draw[thick,ink] (3,2) to[bend left=20] (3,0);
 \foreach \x/\y/\n/\pos in {0/2/u/above,3/2/v/above,3/0/x/below,0/0/y/below}{
  \fill (\x,\y) circle (2.3pt) node[\pos] {$\n$};
 }
 \end{scope}}
\draw[sea,very thick] (0,2)--(3,2) (0,0)--(3,0);
\draw[sea,very thick] (6.3,2)--(9.3,0);
\draw[white,line width=5pt] (6.3,0)--(9.3,2);
\draw[sea,very thick] (6.3,0)--(9.3,2);
\draw[->,thick] (4,1)--(5.3,1);
\end{tikzpicture}
\caption{The curved sides denote the two surviving paths. The
crossing on the right is not a vertex. The new edges connect
endpoints of different paths.}
\label{fig:hamflip}
\end{figure}

For a linear path in which the order is
$\ldots,u,v,\ldots,x,y,\ldots$, the same substitution preserves
both path endpoints. In either case the exchanged edges are
vertex-disjoint. If several edges must be avoided, the calculation
can be iterated provided the needed internal edge of $W$ remains
available at each step. We will obtain this from a counting
condition that holds for \emph{every} cycle or path on the same
vertices.

Call a free orbit irrelevant within a specified class of
assignments if adding or removing the entire orbit keeps the
answer unchanged and keeps the assignment within the class.
Pairing assignments by this toggle makes the signed sum on that
class zero. In our applications the witnesses are modified one
edge at a time, but it is the entire orbit which must be toggled
in the assignment. We always choose the orbit independently of
its own presence.

\subsection{The rectangle present}
\begin{lemma}\label{lem:rectangle}
Under \eqref{eq:abconditions} the following estimates hold.
\begin{enumerate}
\item If $h\ge2b+2s$, then $Z_1=0$.
\item If $h\le2b-1$, then $|Z_1|\le 2^{2s+\binom s2-2}\le2^{12}$.
\end{enumerate}
\end{lemma}
\begin{proof}
In the first case at most $b+s$ vertices of any permitted cycle
lie outside $A$. At least as many lie in $A$. For a cyclic
sequence of vertices partitioned into two sets, the difference
between the numbers of edges internal to the sets is the
difference between the numbers of vertices of the two sets.
This follows by counting the two incident edges at each vertex,
since cross edges are counted once on each side. Hence if there
is any edge internal to $B$ on the cycle, there is an edge
internal to $A$. Fix a nonempty internal edge orbit of $B$.
Whenever the cycle uses an edge in this orbit, exchange it with
an edge of $A$ as in Figure~\ref{fig:hamflip}. Both replacement
edges lie in the rectangle. The number of cycle edges in the
chosen orbit strictly decreases, while the vertex counts stay
the same. This proves irrelevance of the orbit and gives zero.

In the second case first fix all internal choices with at least
one internal edge in either block. For even $h$ an alternating
cycle in the rectangle suffices. For $h=2q+1$ odd, use one
internal edge and alternate across the rectangle on the other
$2q$ steps. This uses $q+1$ vertices on the side with the edge
and $q$ on the opposite side, possible since $q+1\le b$.
Thus acceptance holds regardless of any free pair inside $S$.
There is always such a pair since $s=3$ or $4$. Its two choices
cancel. Only the assignment with no internal edges remains.
There are $2s$ stars and $\binom s2-2$ free pairs inside $S$,
so the absolute value of its contribution is bounded as claimed.
\end{proof}

The second bound does not presume that failure at length $h$
forces failure at all greater allowed lengths. The unanalysed
assignments are bounded by their number. This feature will allow
an arbitrary mixture of parities and gaps in the final application.

\subsection{The rectangle absent}

Every permitted cycle now meets both blocks, since it leaves out
at most $t$ vertices and $b>t$. It has at least $s$ vertices
from each block. In fact it must use an edge internal to each
block. To see this, mark its vertices in $S$ on a circle. There
are at most $s$ gaps between successive marks and each gap is
empty or contains vertices of just one block. At least one gap
is used by the other block. Thus the vertices from a specified
block occupy at most $s-1$ gaps, forcing two consecutive vertices
from that block. There must be marks in the first place because
the cycle visits both blocks without using the rectangle.

Each of $X,Y$ must have at least two elements. For example, a
nonempty run through $A$ must start and end at two distinct marks,
since some vertices of $B$ are present. If $X$ contains a free
pair, fix one such pair by a prescribed ordering. Any cycle using
it has an internal $A$ edge and we may exchange the two, using
the selected stars at the pair. The pair is therefore irrelevant.
The choice of pair used for cancellation depends on $X$ alone.
Apply the same argument to $Y$ among assignments not already
cancelled. Since the only unavailable pairs in $S$ are $e,f$,
the only possibilities left are
\[
                         X,Y\in\{e,f\}.
\]

Suppose $X=Y=e$, with endpoints $u,v$. Every cycle in question
must contain $u,v$. Its two arcs between $u,v$ must account for
both blocks. Each arc meeting a block has all its interior in
that block, because it cannot leave except through $u$ or $v$.
It follows that no pair inside $S$ is used. If the order is
large enough to force additional vertices of $S$, no such cycle
exists. In all cases the answer is independent of the free pairs
in $S$, so their sum cancels. The argument for $X=Y=f$ is
identical. This cancellation needs no assumption that the cycle
is spanning.

For the remaining assignments, take $X=e$ and $Y=f$ first.
Let $d_A,d_B$ be the common component sizes in the two respective
internal graphs. These sizes are positive, including one in an
edgeless block.

\begin{lemma}[Contraction to two required edges]\label{lem:contract}
With the rectangle absent, $X=e$ and $Y=f$, acceptance is
equivalent to the conjunction of the following conditions.
\begin{enumerate}
\item The graph on $S$ formed from the selected free pairs and
two formal edges $e,f$ has a spanning cycle using both formal
edges.
\item $d_A+d_B\ge h-s$.
\end{enumerate}
\end{lemma}
\begin{proof}
Every permitted cycle must visit $A$. A run through this block
has as endpoints on $S$ the two vertices of $e$. It cannot have
a second such run since the two runs would exhaust a simple cycle
and leave no room for $B$. Thus the vertices used from $A$ lie
in one component and form a single path along the cycle.
The analogous assertion for $B$ uses $f$. All of $S$ is covered
because $e\cup f=S$. Replacing the runs by their formal edges
produces the cycle in the first condition. The second follows
because at least $h-s$ vertices must be drawn from the two
components together.

Conversely $h-s\ge2$ by \eqref{eq:abconditions}, and the second
condition allows a choice of integers
\[
              1\le i\le d_A,\qquad 1\le j\le d_B,\qquad
              i+j=h-s .
\]
Indeed one may take $i=\max\{1,h-s-d_B\}$. By
Lemma~\ref{lem:abelian} each component has a spanning path,
whose initial segment of any specified positive order is again
a path. Expand the formal edges of the first condition through
paths of orders $i,j$ in the respective blocks. The two endpoint
stars at each block connect the paths as required. Distinct
blocks have disjoint vertex sets and no vertex of $S$ is
repeated by the expansion, even if the formal edges share a
vertex. The lifted cycle has order exactly $h\in\mathcal L$.
\end{proof}

There is a simple signed count for the first condition. If
$s=3$, the endpoints of the two formal edges not in their
intersection must be connected by the one free pair. Its signed
contribution is $-1$. If $s=4$, the two required edges form a
matching. One of two other perfect matchings must be present
to complete the cycle. Requiring just the first matching leaves
the second freely selectable, giving signed sum zero. The same
holds with roles interchanged. The intersection forces all four
free pairs and has sign $+1$. Inclusion-exclusion gives $-1$
for the union. For both shapes the four stars have total sign
$+1$. Interchanging the assignments of the two blocks gives an
equal contribution.

\begin{proposition}\label{prop:uncross}
The signed accepting sum with rectangle absent is
\[
 Z_0=-2
 \sum_{\substack{H\le D(a),\ K\le D(b)\\
                 (a-|H|)+(b-|K|)\le t}}
                  \mu(0,H)\mu(0,K).
\]
\end{proposition}
\begin{proof}
For any internal choice, the common component size is the
cardinality of the generated subgroup. The inequality of
Lemma~\ref{lem:contract} is then the indicated inequality,
using $a+b=n-s$. The signed sum of the internal choices
generating a specified subgroup is given by
Lemma~\ref{lem:mobius}. Independence of the two actions gives
the product. The preceding count of formal completions and
assignments supplies the factor $-2$.
\end{proof}

For $t<b/2$, both subgroups in this formula must be full.
Even a single proper subgroup would cost at least half its
block. Thus $Z_0=-2m(a)m(b)$ in this range.
For larger $t$ the component sizes have to be retained in the
sum. Merely showing that some assignments permit connected
blocks would not exclude cancellation.

\section{Completing the endpoint proofs}\label{sec:endpoints}

\subsection{The two cycle assertions}

For $h=n$ or $n-1$ it suffices in the two-query calculation to
choose the sizes so that
\begin{equation}\label{eq:nearparts}
                 a>b+s,\qquad b>s,\qquad a+b=n-s,
\end{equation}
with the arithmetic conditions of \eqref{eq:abconditions}.
Indeed $t\le1$ yields $b-t\ge s$, $t<b/2$ and
$h=a+b+s-t\ge2b+2s$. Lemma~\ref{lem:rectangle} gives
$Z_1=0$ and Proposition~\ref{prop:uncross} gives $Z_0\ne0$.
Both tests have the same signed sum for these actions. In fact
this calculation also works for the test for either of the two
lengths when \eqref{eq:nearparts} holds.

For $n\ge94$, apply Lemma~\ref{lem:sizes} with $N=n-s\ge90$.
For smaller $n$ we need only the following table. The columns
headed by the size of $S$ give ordered pairs $(a,b)$.
\begin{center}
\begin{tabular}{@{}crcc@{}}
\toprule
Length & $n$ & $s=3$ & $s=4$\\
\midrule
$n$ & 36 & $(28,5)$ & $(26,6)$\\
$n$ & 72 & $(64,5)$ & $(62,6)$\\
$n-1$ & 38 & $(31,4)$ & $(29,5)$\\
$n-1$ & 74 & $(67,4)$ & $(64,6)$\\
\bottomrule
\end{tabular}
\end{center}
To check exhaustiveness, the least product of two distinct prime
squares is $36$ and the next possible product is $100$. Thus
below $94$ only $36,72$ are divisible by two distinct squared
primes. Apply this to $n$ for the spanning test and to $n-2$
for the almost-spanning test, by the root calculation and
Lemma~\ref{lem:onehole}, respectively. In the table the odd
parts of the smaller block are $1,3,5$, and in each row the
larger block has odd part squarefree and coprime to that of
the smaller block. The strict inequalities in
\eqref{eq:nearparts} follow directly.

For example, at $n=36$ if the two queried edges meet, the
block of size $28$ has a binary part of dimension two and an
odd part of order seven. The signed weight of a connected choice
is $-2$, and that for size five is $-1$. The final sum is
$-4$. For disjoint queried pairs, $26$ and $6$ have connected
weights $+1$ and $+1$, giving $-2$. Thus a strategy changing
the type of the second pair changes the count but cannot make
it vanish.

Together with the regular actions, Theorem~\ref{thm:fixed}
proves the cycle assertion of Theorem~\ref{thm:ham} and
Theorem~\ref{thm:near}. The argument gives the absolute signed
sum as a lower bound on the number of full-depth inputs of
each answer along the selected transcript. The simple upper
bound is to inspect all pairs.

\subsection{The spanning path assertion}

The path calculation uses one fixed vertex and no negative
prefix. By the regular-action argument we need only $n$ with
at least two distinct squared prime divisors. Choose
\[
                 a+b=n-1,\qquad a>b+2,\qquad b\ge2
\]
with odd parts squarefree and coprime. For $n\ge94$ apply
Lemma~\ref{lem:sizes} to $n-1$. For $n=36,72$ take $b=2$,
giving $a=33,69$ respectively. Fix a vertex $v$ and act on
the remaining blocks independently by $D(a)$ and $D(b)$.
In addition to the internal choices, the free orbits are the
rectangle between the blocks and the two stars from $v$.

Suppose the rectangle is present. Every spanning path contains
an internal $A$ edge, since the $b+1$ vertices outside $A$ can
separate at most $b+2$ single vertices of $A$ along a linear
order. Choose an internal orbit of $B$, possible even at $b=2$.
Any use of its edge on a spanning path can be eliminated by the
path version of the exchange in Figure~\ref{fig:hamflip}.
Orient the path to put the chosen $B$ edge first among the
two edges to exchange. New edges are in the rectangle, and the
counting argument guarantees an internal $A$ edge at every step.
Consequently the orbit can be toggled without affecting acceptance,
and the entire contribution vanishes.

Without the rectangle a spanning path must pass from one
block through $v$ to the other. The vertex $v$ cannot be an
endpoint. Its removal leaves exactly two nonempty paths,
one in each block. Hence both stars are required, and so is
connectivity in each internal graph. Conversely these conditions
give spanning paths by Lemma~\ref{lem:abelian} and allow us to
join them at $v$. The stars have positive combined sign. The
signed sum is precisely $m(a)m(b)\ne0$, completing
Theorem~\ref{thm:ham}.

\subsection{Why the path computation needs a different action}

Replacing paths by cycles in the last calculation would give
zero with the rectangle absent. The vertex $v$ would be a cut
vertex. For the cycle test we needed two independent ways to
enter and leave each block. The two absent pairs in the other
calculation are edges whose \emph{absence} keeps the corresponding
attachments from admitting a free toggle. After contraction
these same pairs serve as required formal edges. This accounts
for the usefulness of a prefix even though no positive edges are
forced by the answers.

\section{Arbitrary sets of long lengths}\label{sec:window}

A decision procedure may accept many different lengths. Even if
one knows that each individual test is evasive, it does not
follow formally that their disjunction is evasive. An adversary
that keeps one length undecided may be forced to certify another.
The two-query calculation allows us to handle such disjunctions
without combining decision trees.

\begin{theorem}\label{thm:window}
Fix a real number $c>50$. For all sufficiently large $n$ and
every nonempty set of integers
\[
              \mathcal L\subseteq
              [n/2+cn/\log n,\,n],
\]
the property of containing a cycle of some length in
$\mathcal L$ is evasive. Every correct decision tree has at least
$2^{(\log_2 n)^2/4000}$ full-depth inputs of each answer.
Here $\log$ without a subscript denotes the natural logarithm.
\end{theorem}

In particular, for any fixed $0<\varepsilon<1/2$ the conclusion
holds uniformly over nonempty subsets of
$[(1/2+\varepsilon)n,n]$ once $n$ is sufficiently large. The
constant in the theorem comes from the roughness bound in
Lemma~\ref{lem:density}. No optimality is asserted. The count
grows faster than every fixed power of $n$. It still accounts
for a very small fraction of all graphs.

We explain first how to keep many dimensions in the binary
part of one block. Next we evaluate the signed sum when an
incomplete component in either block is permitted. Finally we
show that the nonzero sum with the rectangle absent dominates
all the terms with the rectangle present.

\subsection{Positioning the blocks}

\begin{lemma}\label{lem:binary-position}
With $h=\min\mathcal L$, $t=n-h$ as in
Theorem~\ref{thm:window} and $s\in\{3,4\}$, one can choose
$a,b$ satisfying \eqref{eq:abconditions} and the arithmetic
conditions following it, with these additional properties.
\begin{enumerate}
\item $h\le2b-1$ or $h\ge2b+2s$.
\item For $u=a,b$, if a subgroup of $D(u)$ has order at least
$u-t$, its index is a power of two at most $R=(\log n)/100$.
\item $2^{\lfloor(\log_2 n)/30\rfloor}$ divides $b$.
\end{enumerate}
\end{lemma}
\begin{proof}
For clarity we record the small extension of
Lemma~\ref{lem:density} needed for the quantitative assertion.
Its proof works unchanged for every power of two $Q\le n^{1/30}$.
In fact, the new progression step is at most
$n^{1/30}4^{\lceil R\rceil}$, so the count in the progression
before the exclusions is at least
\[
 \frac{n^{1-1/30-(\log 4)/100}}{4(\log n)^3}-1.
\]
Divided by $n^{0.9}$ this tends to infinity. The step remains
coprime to every prime greater than $R$ for large $n$.
The bounds for the subsequent exclusions in that proof use only
these properties, proving the extension.

Put $N=n-s$, $w=n/(\log n)^3$. Seek $b$ in the interval
$[N/2-2w,N/2-w]$ and impose $b\equiv0\bmod Q$ for
$Q=2^{\lfloor(\log_2 n)/30\rfloor}$. Use the extended sieve,
which leaves at least $n^{0.9}$ choices. The failure of the
first condition forces $h-2s<2b\le h$, eliminating at most $s$
integers. Choose one of the remaining values and set $a=N-b$.

We have $a>b$ and, uniformly for $u=a,b$,
\[
       u=n/2+O(w),\qquad
       u-t\ge (c-o(1))n/\log n.
\]
Thus $b-t\ge s$ for large $n$. Any subgroup of the indicated
order has index at most
\[
               \frac{u}{u-t}\le
                \left(\frac1{2c}+o(1)\right)\log n<R
\]
because $c>50$. The sieve excludes all odd primes at most $R$
from $a$ and $b$, so the index has no odd prime divisor.
\end{proof}

The choice of which size has high binary divisibility matters.
A given deficit $t$ permits at least as many index levels in the
smaller block as in the larger one, provided its binary dimension
is large enough. Otherwise the sum over the smaller block may
run through \emph{every} dimension and vanish.

\subsection{A normalized partial sum}

For integers $0\le r\le d$ define
\begin{equation}\label{eq:hamnorm}
 T(d,r)=
 \sum_{j=0}^{r}G_2(d,d-j)(-1)^j
                2^{\binom{d-j}2-\binom d2}.
\end{equation}
Here $j$ is the codimension of a binary subspace. This is the
signed subgroup count for indices $1,2,\ldots,2^r$ restricted
to powers of two, divided by the weight of the full group.
The odd component is always full and divides out of the ratio.
This normalization lets us add two partial sums, even when
the dimensions or the odd components differ.

\begin{lemma}\label{lem:hamnorm}
For $0\le r\le d$,
\[
              T(d,r)=(-1)^r
                   \prod_{i=1}^{r}\frac{1-2^{i-d}}{2^i-1}.
\]
Thus $T(d,0)=1$, and for $1\le r\le d$ one has
$T(d,r)\le1/3$. For $r<d$ the value is nonzero.
\end{lemma}
\begin{proof}
The case $r=0$ is immediate and includes $d=0$. If $r=d>0$
the sum is zero by \eqref{eq:partial}, as is the product.
For $0<r<d$, subtract the partial sum through dimension $d-r-1$
from the full zero sum. By \eqref{eq:partial}, division by
$(-1)^d2^{\binom d2}$ gives
\[
       (-1)^r 2^{\binom{d-r}2-\binom d2} G_2(d-1,d-r-1).
\]
Taking orthogonal complements for the standard nondegenerate
pairing identifies this last subspace count with $G_2(d-1,r)$.
Counting ordered independent $r$-tuples in the ambient space
and dividing by the number of ordered bases per subspace gives
\[
         G_2(d-1,r)=
           \prod_{i=1}^{r}\frac{2^{d-i}-1}{2^i-1}.
\]
Since $\sum_{i=1}^r(d-i)=\binom d2-\binom{d-r}2$, this is
the claimed product after normalization. Each factor is
nonnegative and at most one. If $r$ is odd the signed product
is nonpositive. If $r$ is positive and even the factor at $i=2$
is at most $1/3$, giving the stated one-sided estimate.
\end{proof}

The distinction between a one-sided and an absolute estimate
is necessary here. For $r=1$ the value is $-1+2^{1-d}$,
arbitrarily close to $-1$. In the next sum such a negative
value helps when both blocks have additional levels.

\subsection{The two possible losses}

Choose the blocks by Lemma~\ref{lem:binary-position}. For
$u\in\{a,b\}$ write $d_u$ for the exponent of two in $u$, and put
\[
 r_u=\max\{0\le j\le d_u : u(1-2^{-j})\le t,\ j\in\mathbb Z\},
 \qquad T_u=T(d_u,r_u).
\]
The loss $u(1-2^{-j})$ is exactly the number of missing vertices
when the cycle can use just one component of index $2^j$.
All these indices occur as subgroup indices, by choosing
a binary subspace of codimension $j$ and the full odd component.
The position lemma therefore implies
\[
 r_u\le\log_2 R,\qquad
 d_b-r_b\ge\lfloor(\log_2 n)/30\rfloor-\log_2 R
             \ge(\log_2 n)/40
\]
for sufficiently large $n$. In particular $r_b<d_b$.

\begin{proposition}\label{prop:hamvalue}
For these blocks the absent-rectangle contribution is
\begin{equation}\label{eq:hamtwo}
                  Z_0=-2m(a)m(b)(T_a+T_b-1).
\end{equation}
Its magnitude is at least
$\frac23\,2^{\binom{d_b-r_b}2}$.
\end{proposition}
\begin{proof}
In Proposition~\ref{prop:uncross} each subgroup must have order
at least the corresponding block size minus $t$. Thus only
the indicated powers of two occur as indices. Moreover,
two proper subgroups would have a combined loss at least
$(a+b)/2=(n-s)/2>t$. Hence we may sum all allowed subgroups
of the first block with the full second block, then all allowed
subgroups of the second with the full first, subtracting the
pair of full blocks once. Equations~\eqref{eq:hamnorm} and
\eqref{eq:hamtwo} express precisely this calculation.

Since odd parts are squarefree, $|m(u)|=2^{\binom{d_u}2}$.
If $r_b=0$, then $t<b/2$ since $d_b>0$. It follows that
$r_a=0$ and the parenthesis is one. If $r_a>0$ then
$t\ge a/2>b/2$, so $r_b>0$. Both terms are at most $1/3$
by Lemma~\ref{lem:hamnorm}. The parenthesis is at most $-1/3$.
These two cases give the claimed bound even with $d_b$ in place
of $d_b-r_b$.

The remaining case is $r_a=0<r_b$. The parenthesis reduces
to $T_b$. Since $r_b<d_b$, it is nonzero. In the unnormalized
integer $m(b)T_b$, every summand of \eqref{eq:hamnorm} after
multiplication by $m(b)$ is divisible by
$2^{\binom{d_b-r_b}2}$. Thus its magnitude is at least that
large, proving the bound in the last case.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:window}]
The first two negative answers can be given as explained in
Section~\ref{sec:ham}. For either shape of the queried pairs use
Lemma~\ref{lem:binary-position} and act on the remaining blocks.
The first condition of the lemma places the test in one of the
two cases of Lemma~\ref{lem:rectangle}. Therefore
\[
 |Z_0+Z_1|\ge
        \frac23\,2^{\binom{d_b-r_b}2}-2^{12}
             \ge 2^{(\log_2 n)^2/4000}
\]
for large $n$, since the exponent in the first term is at least
$(\log_2 n)^2/3200-O(\log n)$. Theorem~\ref{thm:fixed}
gives the conclusion for both answers at the same prefix.
\end{proof}

\begin{example}
For large $n$ one may allow all prime lengths at least $3n/5$
together with the single additional length $n-2$. One can also
allow precisely the odd lengths above $3n/5$ or precisely the
multiples of seven above that threshold. Only nonemptiness
and the lower bound on the minimum length were needed.
In the first example even nonemptiness requires no theorem on
prime distribution, since $n-2$ is included explicitly.
\end{example}

\section{Thresholds for the longest path and cycle}\label{sec:long}

A cycle on $m+1$ vertices need not contain a cycle on $m$
vertices. Thus even the complete solution of the individual tests
leaves a separate question about circumference. A path on $m+1$
vertices always contains a path on $m$ vertices, so the parallel
path question \emph{is} the exact path problem.

\begin{theorem}\label{thm:long}
There is an absolute $n_0$ such that for all $n\ge n_0$
and simultaneously for all $3\le m\le n$, each of the following
properties is evasive on $n$ vertices.
\begin{enumerate}
\item There is a simple path on at least $m$ vertices.
\item There is a simple cycle on at least $m$ vertices.
\end{enumerate}
\end{theorem}

The threshold $n_0$ is independent of $m$. There is no requirement
that a single graph realize worst-case depth for different trees.
For paths the result also implies the analogous statement with any
nonempty list of allowed orders, since only its minimum matters.
The minimum two gives the nonempty graph test directly.

We first treat thresholds above $n/10$. The possibility of
\emph{increasing} the length in a surgery simplifies the analysis
of the complete rectangle. On the other hand, a short witness
may fail to meet a block at all. We must account for those
witnesses before using the two-block calculation.

\subsection{External choices at a fixed pair of internal graphs}

In the path problem work at the root and fix one vertex, so
$S=\{v\}$ and $s=1$. In the cycle problem take two negative
answers with $S=e\cup f$ as in Section~\ref{sec:ham}. This prefix
is available since $m>n/10$ and $n$ is sufficiently large. Write
\[
 t=\begin{cases}1&\text{for paths},\\2&\text{for cycles},\end{cases}
 \quad
 K=\begin{cases}1&\text{for paths},\\-2&\text{for cycles}.\end{cases}
\]
Here $t$ counts the vertices needed to link two components of a
single block, independently of the deficit used earlier.
Split $N=n-s$ into $a,b$ satisfying
\begin{equation}\label{eq:threshold-parts}
           a>b+s+1,\qquad b>s+2,
\end{equation}
with coprime squarefree odd parts. Use the action of
$D(a)\times D(b)$ on $A,B$ as before. Let $c_A,c_B$ denote the
numbers of vertices in \emph{one} component of the respective
internal graphs. They can equal one. In this section $m>s+2$.

\begin{lemma}[Insertions and exchanges]\label{lem:insert}
The total contribution with the rectangle present is zero.
With the rectangle absent and for cycles, it suffices in taking
the signed sum to keep attachment sets of each block which are
empty, singletons, or one of $e,f$.
\end{lemma}
\begin{proof}
With the rectangle present choose any one internal orbit of $B$.
For a witness using an edge $yz$ of this orbit, if some $x$ of
$A$ is unused replace $yz$ by $yxz$. This increases the order
and uses two available edges. Otherwise the witness contains
all $a$ vertices of $A$ and at most $b+s$ other vertices. In
a path without consecutive vertices of $A$ there can be at most
$b+s+1$ vertices of $A$, and in a cycle at most $b+s$. Thus there
is an internal edge of $A$. Exchange it with $yz$ as in
Figure~\ref{fig:hamflip}. Neither operation adds an internal
edge of $B$. Repeat until the entire chosen orbit is avoided.
This pairs the assignments differing on that orbit.

Now suppose the rectangle is absent in the cycle problem. Fix
both attachment sets. If one set, say for a block $W$, contains
a free pair $yz$, a cycle using that pair can again insert a
fresh vertex of $W$. If every vertex of $W$ occurs and there is
no internal edge of $W$, then each vertex of $W$ must be followed
around the cycle by a different vertex of $S$, impossible since
$|W|>s$. An exchange therefore removes the free pair when insertion
is impossible. Its toggle gives cancellation, since the attachment
sets were fixed independently of its presence. The only sets
containing no free pair have the indicated form, as there are
just two distinct missing pairs.
\end{proof}

This lemma uses a sum over internal choices for the first
cancellation. In the remaining calculation the rectangle is
absent throughout, and all internal choices are held fixed
until the sum over stars and free pairs has been evaluated.

\begin{definition}
Call a block $W$ \emph{small for $m$} if
\[
      c_W+s<m,\qquad
      2c_W+t<m\quad\text{whenever $W$ is disconnected}.
\]
The definition refers to its internal graph. The size of the
vertex set alone need not decide it.
\end{definition}

\begin{lemma}[Two small blocks]\label{lem:small}
If both blocks are small for $m$, the signed accepting sum over
all external choices with rectangle absent is
\begin{equation}\label{eq:small}
                     K\,{\bf1}_{c_A+c_B+s\ge m}.
\end{equation}
\end{lemma}
\begin{proof}
For paths, deleting $v$ leaves at most two nonempty paths.
A path using just one block together with possibly $v$ has
at most $c_W+1$ vertices if it meets only one component, even
when that component is visited twice. With two components it
has at most $2c_W+1$ vertices. Neither suffices. To visit both
blocks requires both stars, and the largest possible order is
$c_A+c_B+1$, achieved by joining two spanning component paths
at $v$. The two stars have sign $+1$ together.

For cycles, keep only attachment sets surviving
Lemma~\ref{lem:insert}. A cycle meeting $W$ and its exterior uses
at least two distinct attachment vertices if it also visits the
other block. Indeed, if it uses only one such vertex, deleting
that vertex leaves a single path, so all remaining vertices
lie in one component of $W$. If the cycle meets only
one block and possibly some of $S$, either it uses a single
component and has order at most $c_W+s$, or it uses at least two
components. In the second case each component needs two incident
edges to the attachment vertices. The two available vertices have
just four incidences in total, so exactly two components occur
and the cycle alternates between their paths and the two
attachment vertices. It has order at most $2c_W+2$. Smallness
rules out both alternatives. A cycle in $S$ alone is too short.

Thus both blocks must occur, and the two attachment sets must
each be $e$ or $f$. Each block contributes a single nonempty
path between its two attachments. Indeed two separate visits
to the block would consume all four incidences at the two
attachments and close a cycle there, with no way to include the
other block. If the two pairs coincide, the two paths exhaust the
cycle and no free pair of $S$ affects acceptance. This case
cancels by toggling any free pair.

With distinct attachment pairs, every vertex of $S$ occurs.
Replace the paths through the blocks by two formal edges on
$S$. If $s=3$ the third edge is required. If $s=4$ either of the
two matchings between the ends of the formal edges will do. The
first case has sum $-1$. In the second case, each individual
matching leaves a free edge, and the intersection requires all
four edges. Inclusion and exclusion again give $-1$. In either
case the formal cycle can be expanded to order $c_A+c_B+s$
by Lemma~\ref{lem:abelian}, which is also an upper bound.
The four stars together have positive sign, and there are
two assignments of the pairs to the blocks. This proves
\eqref{eq:small}.
\end{proof}

\begin{lemma}[One block supplying a witness]\label{lem:large}
Suppose $B$ is small for $m$. The same external sum is zero
if $c_A\ge m$, or if $A$ is disconnected with $2c_A+t\ge m$.
\end{lemma}
\begin{proof}
In the first case an internal path or cycle suffices by
Lemma~\ref{lem:abelian}, leaving at least one free star.
In the second case, for paths, the star to $A$ suffices to
join spanning paths of two components through $v$. Without
that star, acceptance cannot depend on the star to $B$ since
$B$ is small. In both cases the latter toggle gives zero.

For cycles, any surviving two-element attachment set of $A$
suffices, by joining one spanning path in each of two components
through the two attachment vertices. This works even when the
two attachment vertices are nonadjacent. With fewer attachments,
a cycle visiting $A$ is confined to a single component of $A$
with at most one additional vertex. It is independent of free
pairs in $S$. No cycle avoiding $A$ suffices, by smallness of
$B$ and the restriction on its attachment sets. Thus in all
cases there is a free pair in $S$ which cancels the sum.
\end{proof}

\subsection{Large thresholds}

Let $0.52n\le m\le n$. Choose
\[
                  0.503n<a<0.507n,\qquad b=n-s-a
\]
by Lemma~\ref{lem:density}. When $N=n-s$ is even take $a$ odd
so both blocks are odd. When $N$ is odd require $256\mid a$,
so $b$ is still odd. The interval has the required length for
all large $n$, and \eqref{eq:threshold-parts} holds. Both blocks
are small for $m$ for every internal choice. Indeed the order of
a component is at most its block size, and for a proper subgroup
twice its order is at most that size. Even after adding $s$ or
$t$ the resulting upper bounds are below $m$.

By Lemma~\ref{lem:small}, a contributing pair of subgroups has
both orders greater than $0.01n$, since the other order is at most
$0.507n$ and $m-0.507n-s>0.01n$. Therefore both must include the
full odd part for all sufficiently large $n$. In particular $B$
is connected. If $a$ is odd the only surviving pair consists of
the two full groups, which do qualify since $m\le n$.

Otherwise let $2^d\parallel a$. With $B$ connected the sole
remaining condition is
\[
                  c_A\ge m-b-s.
\]
As a function of the dimension of the chosen binary subspace of
$D(a)$, the left side increases from $a/2^d$ to $a$. The lower
endpoint is at most $a/256<0.01n$ and fails, while the upper
endpoint succeeds. Corollary~\ref{cor:trunc} gives a nonzero
signed sum. Multiplication by the weight of the full group
of $B$ and by $K$ preserves nonvanishing. This proves the two
assertions in this range, by Theorem~\ref{thm:fixed}.

\subsection{Intermediate thresholds}

For $n/10<m<0.52n$ put
\[
             0.76m<b<0.77m,\qquad a=N-b,\qquad z=m-b-s .
\]
Then $a>m$ with a margin linear in $m$, since
$a-m>n-1.77m-s$. In particular \eqref{eq:threshold-parts}
holds. We will choose $b$ in this interval so that the exact
power of two dividing $a$ places its smallest component with
full odd part just above the lower bound $z$.

\begin{lemma}\label{lem:place}
One can meet the sieve conditions of Lemma~\ref{lem:density}
and impose
\[
                  2^d\parallel a,\qquad
                  d=\lfloor\log_2(a/z)\rfloor.
\]
\end{lemma}
\begin{proof}
Viewed as a function of the real variable $b$, the ratio
$(N-b)/(m-b-s)$ is increasing, since the numerator minus the
denominator equals $n-m>0$. Its largest value divided by its
smallest is at most
\[
                 \frac{0.24m-s}{0.23m-s}<2
\]
for large $n$. Hence the floor takes at most two values, each
on an interval. Choose an open subinterval of length $0.004m$
on which it is constant. On this subinterval
$2^{d+1}\le2n/(0.23m-s)$ is bounded absolutely. Apply
Lemma~\ref{lem:density} to the reflected interval for $a$ with
$a\equiv2^d\bmod 2^{d+1}$. The interval has length greater than
$0.0004n$ and the chosen congruence is exactly the required one.
\end{proof}

The block $B$ is small, since $b+s<m$ and in the disconnected
case $2c_B\le b$. If $A$ is connected, then $c_A=a>m$ and
Lemma~\ref{lem:large} applies. If $A$ is disconnected with
$2c_A+t\ge m$, the same lemma applies. Otherwise $c_A<(m-t)/2$
and $c_A+s<m$, so $A$ too is small. In this last case, if
$B$ is disconnected we have
\[
            c_A+c_B+s<m/2+b/2+s<m
\]
and the term vanishes. Consequently the precise surviving
conditions are
\begin{equation}\label{eq:mid}
             c_B=b,\qquad z\le c_A<(m-t)/2.
\end{equation}
For sufficiency note that the upper bound on $c_A$ already
precludes connectivity of $A$.

Since $z>0.23m-s$ and $m>n/10$, the sieve ensures that missing
an odd factor would give $c_A<a/R<z$ for large $n$. The possible
sizes with full odd part are $a/2^j$ for $0\le j\le d$. The
smallest one satisfies
\[
             z\le a/2^d<2z<(m-t)/2,
\]
by the floor condition and $z<0.24m-s$. The largest one fails
the strict upper bound. Hence the permitted \emph{dimensions}
$d-j$ form a nonempty proper initial interval. This time it
is the other end of the dimension range that survives. Apply
Corollary~\ref{cor:trunc}, multiply by $K\mu(0,D(b))$, and use
Theorem~\ref{thm:fixed}.

\begin{example}[Why the lowest dimension matters]
Suppose the ratio $a/z$ lies between eight and sixteen, with
sixteen excluded. The congruence modulo sixteen makes $a/8$
the smallest possible component with full odd part. If the
ratio is close to eight, $a/4$ may also satisfy the upper
bound in \eqref{eq:mid}. The first two dimension weights then
sum to $1-7=-6$ before including the odd factor. If only
dimension zero survives the sum is one. Selecting the
congruence ensures nonvanishing without deciding which of these
situations occurs.
\end{example}

\subsection{Short thresholds and sums of primes}

For the remaining range we use a different action at the root.
The following elementary observation explains the number-theoretic
input.

\begin{proposition}\label{prop:shortprime}
Suppose $n$ is a sum of primes each at least $m\ge3$, with
at most one distinct prime occurring more than once. The tests
for a path and a cycle of order at least $m$ are evasive.
\end{proposition}
\begin{proof}
Make one block for each summand, including separate blocks for
repeated summands. Let the product of cyclic groups of those
orders act independently. This group is allowed by
Lemma~\ref{lem:groups}. Each internal orbit is a spanning cycle
on its block since every nonzero difference generates that group.
Each orbit between distinct blocks is a complete bipartite graph.
Alternating through equally many vertices on both sides gives
a cycle on twice the smaller block size. Thus every nonempty
orbit selection already contains a sufficiently long cycle and
also a sufficiently long path. The empty selection fails both
tests. The signed accepting sum is $-1$ for each test.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:long}]
Matom\"aki, Maynard and Shao \cite[Theorem~1.1]{GMMS} show in
particular that every sufficiently large odd integer $u$ is a
sum of three primes each $u/3+o(u)$. For odd $n$ take $u=n$.
Three summands can have at most one distinct repeated prime.
For even $n$ take an odd integer $v$ within one of $0.63n$
and apply the same theorem to $v$. Take just one of its three
primes, say $p$. Thus $p=0.21n+o(n)$. Apply the theorem again to
the odd integer $u=n-p$. The three primes in this decomposition
are each $(0.79/3)n+o(n)$, hence larger than $p$ for large $n$.
Together with $p$ they sum to $n$ and at most one prime is repeated.
In both parities \emph{every} block is larger than $n/5$, a margin
we will use again below. This gives the hypothesis of
Proposition~\ref{prop:shortprime} for every $m\le n/10$.

The two preceding ranges used only inequalities uniform in $m$
and sieve estimates uniform in the interval and the allowed
congruence. The finite choices of $s$ cause no loss of
uniformity. Taking the maximum of the required order cutoffs
proves the theorem.
\end{proof}

\section{Arbitrary lists, uniformly in the order}\label{sec:all}

We now remove the restriction on the set of lengths in the
large-order result. The threshold proof does not directly allow
gaps. If the only acceptable length in reach is $h$, inserting
a vertex can destroy the witness. We first show that one can
compensate for an insertion by shortening a different segment
of the cycle. A second change is arithmetic. We let the binary
dimension run well beyond the last dimension that is needed,
so that even a sum over an interior interval has large magnitude.

\begin{theorem}\label{thm:all}
For all sufficiently large $n$ and \emph{every} nonempty
$\mathcal L\subseteq\{3,\ldots,n\}$ the test for a cycle of
some order in $\mathcal L$ is evasive. If in addition
\[
                       \min\mathcal L\ge500n/\log n,
\]
then every deterministic tree has at least
$2^{(\log_2 n)^2/4000}$ full-depth inputs of each answer.
\end{theorem}

There is one order cutoff in this theorem. In particular it
applies if the list is chosen as an arbitrary function of $n$,
even if the choice at one order is unrelated to every other
choice. A description of the list need not be efficient. The
list is given to the algorithm without charge.

\subsection{Small minima and a product of rejecting sums}

The prime partition allows a different use of pancyclicity.
Here a single internal orbit may fail the test. The negative
sign of each such orbit is essential to the argument.

\begin{proposition}\label{prop:shortlist}
Suppose $n$ is a sum of primes each greater than $2h$, where
$h=\min\mathcal L$, and at most one distinct prime occurs more
than once. If $\mathcal L$ contains an even length at most $2h$,
the absolute signed sum for independent translations on the
prime blocks is
\[
                 \prod_{i:\,p_i\notin\mathcal L}\frac{p_i-3}{2}.
\]
Here $p_i$ is the size of block $i$, and equal block sizes occur
with their multiplicities.
\end{proposition}
\begin{proof}
Write $\ell$ for an allowed even length at most $2h$. Every
complete rectangle between blocks contains $C_\ell$. Rejection
therefore forces all rectangles absent. With them absent, cycles
are internal to blocks and rejection factors over those blocks.

In the cyclic action on $p_i$ points, a single difference pair
gives a spanning cycle. At least two pairs give a connected graph
of valency at least four, hence a cycle of order $\ell$ by
Theorem~\ref{thm:even-cayley}. The empty choice always rejects.
Consequently the rejecting weight of block $i$ is one if
$p_i\in\mathcal L$, and otherwise
\[
                   1-\frac{p_i-1}{2}=-\frac{p_i-3}{2}.
\]
Multiply these weights. The total signed sum over all graphs in
orbit coordinates is zero, so the accepting weight is the negative
of the rejecting weight. All factors are nonzero since $p_i>2h$.
\end{proof}

For $h\le n/10$ and $n$ sufficiently large we have just such
a partition, by the proof of Theorem~\ref{thm:long}. If there
is no permitted even length up to $2h$, then $h=2q+1$ is odd.
Take the least power of two $b>q$ as in Theorem~\ref{thm:odd}.
Then $b\le2q<h$, $a=n-b\ge q+1$, and the complete cut supplies
no permitted even length by itself. Lemma~\ref{lem:cut} applies.
This proves the qualitative claim in the entire small range.

\subsection{Preserving an exact length at a missing rectangle}

For the next calculation work at the two-negative prefix with
the notation of Section~\ref{sec:long}. Thus $s=3$ or $4$,
$t=2$ in the smallness condition and $m=h$. Suppose $h>2s$,
$b>s+2$ and $a>b+s+1$. We do not require a cycle to meet both
blocks at this stage.

\begin{lemma}[Compensated insertion]\label{lem:exactinsert}
With the rectangle absent, fix both attachment sets. If the
attachment set of a block $W$ contains a free pair $yz$, then
every simple cycle of order greater than $2s$ using $yz$ can
be replaced by one of the same order avoiding $yz$.
\end{lemma}
\begin{proof}
If an internal edge of $W$ occurs, use the exchange in
Figure~\ref{fig:hamflip}. Otherwise each vertex of $W$ on
the cycle is followed by a distinct vertex of $S$. There
are at most $s$ such vertices of $W$ and we can choose an
unused $w\in W$.

Mark all vertices of $S$ on the cycle. The pair $yz$ gives an
empty gap between two consecutive marks. Each nonempty gap
contains only vertices from one block since the rectangle is
absent. If every gap had at most one vertex the cycle would
have order at most $2s$. A gap of at least two vertices must
therefore occur, and it is in the other block since there is
no internal edge of $W$.

Write the beginning of that gap, including its preceding mark,
as $x,u_1,u_2$. The edge $xu_1$ certifies that the entire star
to this other block is present, so $xu_2$ is available. Delete
$u_1$ and join $x$ to $u_2$. Replace $yz$ by $ywz$. The two
changes act on distinct gaps and are compatible even when $x$
is an endpoint of $yz$. All vertices of the resulting cycle
are distinct, and the net change of order is zero.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=.85cm]
\foreach \y in {0,2}{
 \foreach \x/\v in {0/y,3/z,6/x,9/u_2,10.6/u_3}{
  \fill[ink] (\x,\y) circle (2.5pt);
  \node[above] at (\x,\y) {$\v$};}
 \draw[ink,thick] (9,\y)--(10.6,\y);
 \draw[ink,densely dashed] (3,\y)--(6,\y);
}
\draw[thick,sea] (0,2)--(3,2) (6,2)--(9,2);
\fill[sea] (7.5,2) circle (2.7pt);
\node[above] at (7.5,2) {$u_1$};
\draw[thick,sea] (0,0)--(3,0) (6,0)--(9,0);
\fill[sea] (1.5,0) circle (2.7pt);
\node[above] at (1.5,0) {$w$};
\draw[ink,->] (4.5,1.65)--(4.5,.45);
\end{tikzpicture}
\caption{Moving one position from a long gap to an empty gap.
The dashed segment denotes an unchanged portion of the cycle.
The inserted vertex $w$ and the deleted vertex $u_1$ are in
different blocks. The closing part of the cycle is omitted.}
\end{figure}

\begin{proposition}\label{prop:exactloss}
Assume also that $a>h$, $b+s<h$, $h>2s+2$ and
$h/2+b/2+s<h$. With the rectangle absent and internal choices
fixed, the signed sum over stars and free pairs for the list
test is
\[
          -2\,{\bf1}_{c_B=b}\,
             {\bf1}_{h-b-s\le c_A<(h-2)/2}.
\]
\end{proposition}
\begin{proof}
First remove all attachment sets containing a free pair by
Lemma~\ref{lem:exactinsert}. This step applies to each member
of the list. The remaining attachment sets have size at most two,
and the only two-element possibilities are $e$ and $f$. The
block $B$ is small for $h$.

If $A$ is connected and has a star, the corresponding vertex of
$S$ closes a path on $h-1$ vertices in $A$. Thus the minimum
length is available. If there is no such star, a witness must be
internal to $A$, since $B$ together with $S$ is too small. We do
not need to know whether an internal witness exists. Its existence
is independent of the free pairs of $S$, and their sum vanishes
in either case.

If $A$ is disconnected and $2c_A+2\ge h$, then any two attachments
to $A$ suffice. Write $h-2$ as a sum of two positive integers
at most $c_A$ and use paths of those orders in two distinct
components. The two attachment vertices join them to give $C_h$.
If there is at most one attachment to $A$, every cycle meeting
$A$ is internal to it or uses just that one outside vertex.
Again the choice of free pairs inside $S$ is immaterial.

Otherwise $c_A<(h-2)/2$ and $c_A+s<h$. Both blocks are small.
The necessity argument of Lemma~\ref{lem:small} concerns all
cycles of order at least $h$. For the surviving assignments of
distinct attachment pairs the converse holds at order exactly
$h$, by splitting $h-s$ between two nonempty component paths as
in Lemma~\ref{lem:contract}. The case of equal pairs still
cancels because all permitted cycles there avoid the free pairs.
Thus the weight is $-2$ precisely when $c_A+c_B+s\ge h$.
A disconnected $B$ would give
$c_A+c_B+s<h/2+b/2+s<h$, so the stated formula follows.
\end{proof}

The connected case illustrates the change from the threshold
argument. A spanning cycle in $A$ alone could have an order
outside the list. The external sum cancels even in that case.
This avoids assuming any odd pancyclicity of the internal graph.

\subsection{An interior interval of binary dimensions}

For an integer $v\ne0$ let $\nu_2(v)$ denote the largest exponent
of two dividing $v$. For a binary subspace of dimension $i$, its
M\"obius weight has valuation $\binom i2$. We need to know the
valuation after all subspaces of that dimension have been counted.

\begin{lemma}\label{lem:valuation}
If $\varnothing\ne I\subseteq\{1,\ldots,d\}$ and $i_0=\min I$,
then
\[
       U_I=\sum_{i\in I}G_2(d,i)(-1)^i2^{\binom i2}
       \quad\text{satisfies}\quad
       U_I\ne0,\qquad \nu_2(U_I)=\binom{i_0}2 .
\]
\end{lemma}
\begin{proof}
The recurrence in Lemma~\ref{lem:mobius} reduces $G_2(d,i)$
modulo two for $i>0$ to $G_2(d-1,i-1)$. Iteration ends at one.
Thus every multiplicity is odd. For $i\ge1$ the exponents
$\binom i2$ increase strictly. Upon division by
$2^{\binom{i_0}2}$ just the first summand is odd.
\end{proof}

In particular an interior interval costs no cancellation at its
least dimension. The exclusion of zero has content. At dimensions
zero and one the valuations agree, and for $d=1$ the full sum
vanishes.

\begin{proposition}\label{prop:middleall}
Uniformly for
\[
                     500n/\log n\le h<0.52n
\]
at sufficiently large orders, the quantitative conclusion of
Theorem~\ref{thm:all} holds for every list of minimum $h$.
\end{proposition}
\begin{proof}
Take the two absent answers and put $N=n-s$. Choose
\[
       0.76h<b<0.77h,\qquad a=N-b,\qquad
       2^{\lfloor(\log_2 n)/30\rfloor}\mid a
\]
by the extended sieve proved in Lemma~\ref{lem:binary-position}.
We use just the progression estimate in its proof on the reflected
interval, whose length $0.01h$ exceeds $n/(\log n)^3$.
In particular the odd parts are squarefree, relatively prime
and have no prime divisor at most $R=(\log n)/100$.
The bounds $a>h$, $a>b+s+1$, $b>s+2$, $b+s<h$ and
$h/2+b/2+s<h$ follow uniformly from $h<0.52n$ and $h\to\infty$.
Consequently Proposition~\ref{prop:exactloss} applies.

Set $z=h-b-s$. We have
\[
       z>0.23h-s>100n/\log n=n/R,\qquad
       2z<0.48h<(h-2)/2 .
\]
Any component of $A$ of order at least $z$ must therefore contain
the full odd factor in its generating subgroup. Put $d=\nu_2(a)$.
The permissible indices $2^j$ are given by
\[
                 0\le j\le d,\qquad z\le a/2^j<(h-2)/2 .
\]
This set is nonempty. Take $j_*=\lfloor\log_2(a/z)\rfloor$,
so $z\le a/2^{j_*}<2z$. Also $0\le j_*\le\log_2 R<d$
for sufficiently large $n$. Every permissible index has
$j\le j_*$, so the dimensions $i=d-j$ in this set satisfy
\[
                i\ge\lfloor(\log_2 n)/30\rfloor-\log_2 R
                         \ge(\log_2 n)/40 .
\]
Write $I$ for the set of those dimensions and $i_0$ for its minimum.

By Proposition~\ref{prop:exactloss} and Lemma~\ref{lem:mobius},
$Z_0$ is $-2$ times the connected weight of $B$, times the
M\"obius number of the odd part of $D(a)$, times $U_I$.
The first weight is a nonzero integer and the odd factor has
absolute value one. Hence Lemma~\ref{lem:valuation} gives
\[
                         |Z_0|\ge2\cdot2^{\binom{i_0}2}.
\]

With the rectangle present, $h\le2b-1$. Any internal edge
in either block suffices for an $h$-cycle, by alternating for
even $h$ and using one internal edge for odd $h$. As in the
second part of Lemma~\ref{lem:rectangle}, a free pair in $S$
then cancels the sum. This part of the calculation uses only
the block sizes and does not require that every witness visit
both blocks. With all internal orbits absent there are at most
$2^{12}$ assignments. Thus
\[
            |Z_0+Z_1|\ge2\cdot2^{\binom{i_0}2}-2^{12}
                     \ge 2^{(\log_2 n)^2/4000}
\]
for large $n$, by the same exponent comparison as in
Theorem~\ref{thm:window}. Apply Theorem~\ref{thm:fixed}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:all}]
For $h\ge0.52n$ apply Theorem~\ref{thm:window} with, for example,
$c=51$. For large enough $n$ the whole range lies in its window.
Proposition~\ref{prop:middleall} completes the quantitative claim.
The short-list argument covers every $h\le n/10$, and
$500n/\log n\le n/10$ eventually. The ranges therefore overlap,
with all order requirements independent of $\mathcal L$.
\end{proof}

The numerical constants emphasize uniformity. In particular
the last comparison alone asks for $\log n\ge5000$.
It would be misleading to read this argument as a practical
finite verification of all mixed lists. The all-orders theorems
for individual lengths and for lists of one parity use neither
this comparison nor any prime distribution estimate.

\section{Two known nonedges and a finite example}\label{sec:host}

There is a distinction between a lower bound at the root and a
lower bound following two particular answers. The latter has
an interpretation as a new query problem. Fix a set $J$ of
pairs in advance, tell the algorithm that these pairs are absent,
and let the input vary over arbitrary subgraphs of $K_n-J$.
The available queries are the remaining $\binom n2-|J|$ pairs.
This problem need not be invariant under every permutation of
the vertices. It still makes sense to ask whether all the
available queries are needed.

\begin{corollary}\label{cor:host}
Let $|J|\le2$. In the host $K_n-J$ the following tests require
every available query in the deterministic worst case.
\begin{enumerate}
\item For every $n\ge94$, any nonempty list contained in
$\{n-1,n\}$.
\item For all sufficiently large $n$, any nonempty list of
minimum at least $500n/\log n$. In this case the lower bound
$2^{(\log_2 n)^2/4000}$ on the number of full-depth inputs of
each answer still holds.
\end{enumerate}
\end{corollary}
\begin{proof}
For exactly two missing pairs, use them as $e,f$ and apply the
signed test to the available variables at the root. In the first
claim, Lemma~\ref{lem:sizes} gives \eqref{eq:nearparts} for
either value of $s$. The calculation in Section~\ref{sec:endpoints}
applies even if both lengths are permitted. In the second claim
use the proofs of Theorem~\ref{thm:window} and
Proposition~\ref{prop:middleall}, each of which treats both
shapes and every placement of the two pairs. The order cutoff
can be chosen to satisfy $n/2+51n/\log n\le0.52n$.

If fewer pairs are specified, answer further queries negatively
until two pairs are missing. Before the second pair is specified
the tree cannot have stopped, since one may extend the missing
set to two pairs and the assertion already proved gives both
answers on that restriction. For a fixed tree this determines
one transcript to which the previous counts apply. Each input
counted on the smaller host lifts uniquely along that transcript,
and every query on the larger host is made.
\end{proof}

A related consequence distinguishes these arguments from a
certificate for just one specially chosen strategy. A monotone
Boolean function on the available pairs has a \emph{pivotal
pair of inputs} if they differ on one query and have opposite
answers. Prune a correct tree at constant nodes. At its last
level the two children are a rejecting and an accepting input.
Each lower bound $L$ on full-depth rejecting inputs valid for
all trees therefore yields $L$ disjoint pivotal pairs in the
original tree whose distinguishing queries come last. The
identity of this last query may vary from pair to pair. For
cycle containment the distinguishing graph edge belongs to
every permitted cycle in the accepting graph, since deleting it
leaves the rejecting graph. In the two-nonedge case the same
statement holds with both specified pairs absent in every graph.

\subsection{A numerical instance independent of prime estimates}

Here is an explicit order where arbitrary gaps above a minimum
strictly below half the order can be treated with a large count.
It also illustrates why the powers of two may be concentrated
in a single block.

\begin{proposition}\label{prop:concrete}
Let $n=98\,307$ and let $\mathcal L$ be any list of cycle lengths
with minimum $43\,000$ or $43\,001$. On $K_n$
or on $K_n$ with one or two specified edges deleted, every
correct decision tree has at least $2^{92}-4096$ inputs of
each answer requiring all available queries.
\end{proposition}
\begin{proof}
As in Corollary~\ref{cor:host} it suffices to treat exactly
two deleted pairs. Put $h=43\,000$. For both placements choose
$a=65\,536=2^{16}$, giving the following parameters.
\[
 \begin{array}{c|r|r|r|r}
 s& b=n-s-a & h-b-s &(h-2)/2 & 2b-1\\ \hline
 3&32\,768&10\,229&21\,499&65\,535\\
 4&32\,767&10\,229&21\,499&65\,533
 \end{array}
\]
The first $b$ is $2^{15}$ and the second is $7\cdot31\cdot151$,
a product of distinct primes. Thus the product group qualifies
in either case. The inequalities of Proposition~\ref{prop:exactloss}
hold directly. In particular $b+s=32\,771<h$ and
$h/2+b/2+s<38\,000<h$.

For the absent rectangle $B$ must be connected, and the only
power of two in $[10\,229,21\,499)$ is $16\,384=2^{14}$. Hence
\[
      |Z_0|=2\cdot|m(b)|\cdot G_2(16,14)\cdot2^{91}
                      \ge2^{92}.
\]
Here $|m(b)|$ is $2^{105}$ for the meeting pair pattern and one
for the disjoint pattern. For the present rectangle, $h$ is even
and $h\le2b$. The rectangle itself contains an $h$-cycle, so in
fact $Z_1=0$ by toggling any internal orbit. Thus we have the
stronger bound $2^{92}$ for this minimum even before using
the subspace multiplicity.

For minimum $43\,001$ the error term is useful. The new interval is $[10\,230,21\,499.5)$, with the
same unique power of two, and the block inequalities still
hold. The rectangle need no longer supply a permitted cycle
by itself. Once any internal edge is present, the odd length
$43\,001$ can be obtained by alternating after that edge.
Only the choices with all internal orbits absent remain after
cancellation, giving $|Z_1|\le4096$. Therefore $2^{92}-4096$
is a common lower bound for both minima, independent of all
larger entries.
\end{proof}

\subsection{Scope of the conclusions}

The exact all-orders result concerns one prescribed length or a
list of one parity, with additional mixed lists covered by the
finite criteria. The uniform theorem for unrestricted lists
allows finitely many exceptional orders. Eliminating those
possible exceptions would require an all-orders argument for
mixed lists. Another question is whether the count of full-depth
inputs can be strengthened uniformly for bounded minima. The example above depends on a
component of prescribed binary dimension remaining available
for both shapes of the first two pairs. The general conjecture for monotone
properties allows minimal graphs of arbitrary structure, far
beyond the cycles used in the contraction and expansion steps.


\begin{thebibliography}{99}
\bibitem{LABM}
B.~Alspach, T.~Bendit and C.~Maitland,
Pancyclicity and Cayley graphs on abelian groups,
\emph{Journal of Graph Theory} \textbf{74} (2013), 260--274.
\url{https://doi.org/10.1002/jgt.21708}.


\bibitem{RBBKN}
L.~Babai, A.~Banerjee, R.~Kulkarni and V.~Naik,
Evasiveness and the distribution of prime numbers,
\emph{STACS 2010}, LIPIcs \textbf{5} (2010), 71--82.
\arx{1001.4829}.


\bibitem{RBest}
M.~R.~Best, P.~van Emde Boas and H.~W.~Lenstra, Jr.,
A sharpened version of the Aanderaa--Rosenberg conjecture,
Report ZW 30/74, Mathematisch Centrum, Amsterdam, 1974.


\bibitem{LBog}
Z.~R.~Bogdanowicz, Pancyclicity of connected circulant graphs,
\emph{Journal of Graph Theory} \textbf{22} (1996), 167--174.



\bibitem{RBollobas}
B.~Bollob\'as, Complete subgraphs are elusive,
\emph{Journal of Combinatorial Theory, Series B} \textbf{21}
(1976), 1--7. \url{https://doi.org/10.1016/0095-8956(76)90021-6}.


\bibitem{RCKS}
A.~Chakrabarti, S.~Khot and Y.~Shi,
Evasiveness of subgraph containment and related properties,
\emph{SIAM Journal on Computing} \textbf{31} (2002), 866--875.
\url{https://doi.org/10.1137/S0097539700382005}.


\bibitem{HCr}
G.~A.~Croes, A method for solving traveling-salesman problems,
\emph{Operations Research} \textbf{6} (1958), 791--812.
\url{https://doi.org/10.1287/opre.6.6.791}.



\bibitem{RCN}
R.~Curticapean and D.~Neuen, Counting small induced subgraphs:
hardness via Fourier analysis, \arx{2407.07051}.


\bibitem{HGao}
S.~X.~Gao, On the elusiveness of Hamiltonian property,
\emph{Acta Mathematicae Applicatae Sinica, English Series} \textbf{17} (2001), 129--138.
\url{https://doi.org/10.1007/BF02669693}.


\bibitem{GHall}
P.~Hall, The Eulerian functions of a group,
\emph{Quarterly Journal of Mathematics, Oxford Series} \textbf{7}
(1936), 134--151.


\bibitem{FJonsson}
J.~Jonsson,
Optimal decision trees on simplicial complexes,
\emph{Electronic Journal of Combinatorics} \textbf{12} (2005), R3.
\url{https://doi.org/10.37236/1900}.


\bibitem{FKSS}
J.~Kahn, M.~Saks and D.~Sturtevant,
A topological approach to evasiveness,
\emph{Combinatorica} \textbf{4} (1984), 297--306.
\url{https://doi.org/10.1007/BF02579140}.


\bibitem{RKK}
D.~J.~Kleitman and D.~J.~Kwiatkowski,
Further results on the Aanderaa--Rosenberg conjecture,
\emph{Journal of Combinatorial Theory, Series B}
\textbf{28} (1980), 85--95.


\bibitem{RKT}
T.~Korneffel and E.~Triesch, An asymptotic bound for the
complexity of monotone graph properties,
\emph{Combinatorica} \textbf{30} (2010), 735--743.


\bibitem{RKP}
R.~Kulkarni and S.~Podder, Quantum query complexity of subgraph
isomorphism and homomorphism, \arx{1509.06361}.


\bibitem{GMMS}
K.~Matom\"aki, J.~Maynard and X.~Shao, Vinogradov's theorem with
almost equal summands, \emph{Proceedings of the London Mathematical
Society} \textbf{115} (2017), 323--347. \arx{1610.02017}.



\bibitem{FMiller}
C.~A.~Miller,
Evasiveness of graph properties and topological fixed-point theorems,
\emph{Foundations and Trends in Theoretical Computer Science}
\textbf{7} (2011), 337--415.
\url{https://arxiv.org/abs/1306.0110}.


\bibitem{FMunkres}
J.~R.~Munkres,
\emph{Elements of Algebraic Topology},
Addison-Wesley, 1984.


\bibitem{FOliver}
R.~Oliver,
Fixed-point sets of group actions on finite acyclic complexes,
\emph{Commentarii Mathematici Helvetici}
\textbf{50} (1975), 155--177.


\bibitem{RRV}
R.~L.~Rivest and J.~Vuillemin, On recognizing graph properties
from adjacency matrices, \emph{Theoretical Computer Science}
\textbf{3} (1976), 371--384.


\bibitem{RRosenberg}
A.~L.~Rosenberg, On the time required to recognize properties
of graphs: a problem, \emph{SIGACT News} \textbf{5} (1973),
no.~4, 15--16.


\bibitem{GRota}
G.-C.~Rota, On the foundations of combinatorial theory. I. Theory of
M\"obius functions, \emph{Zeitschrift f\"ur Wahrscheinlichkeitstheorie
und Verwandte Gebiete} \textbf{2} (1964), 340--368.


\bibitem{RST}
R.~Scheidweiler and E.~Triesch, A lower bound for the complexity
of monotone graph properties, \emph{SIAM Journal on Discrete
Mathematics} \textbf{27} (2013), 257--265.
\url{https://doi.org/10.1137/120888703}.


\bibitem{RShi}
R.~Shi, Eventual evasiveness of subgraph containment,
\href{https://hexagonmath.org/pdf/2612.02780v1}{Hexagon 2612.02780v1},
2026.


\bibitem{FSmith}
P.~A.~Smith,
Transformations of finite period,
\emph{Annals of Mathematics} (2) \textbf{39} (1938), 127--164.


\bibitem{RSW}
X.~Sun and C.~Wang, An $\Omega(n^{3/2})$ randomized query lower
bound for monotone graph properties, \arx{2612.06110v2}.


\bibitem{TTr1}
E.~Triesch, Some results on elusive graph properties,
\emph{SIAM Journal on Computing} \textbf{23} (1994), 247--254.
\url{https://doi.org/10.1137/S009753979119415X}.


\bibitem{TTr2}
E.~Triesch, On the recognition complexity of some graph properties,
\emph{Combinatorica} \textbf{16} (1996), 259--268.
\url{https://doi.org/10.1007/BF01844851}.


\bibitem{GCayley}
D.~Witte and J.~A.~Gallian, A survey: Hamiltonian cycles in Cayley graphs,
\emph{Discrete Mathematics} \textbf{51} (1984), 293--304.
\url{https://doi.org/10.1016/0012-365X(84)90010-4}.


\bibitem{TYao}
A.~C.-C.~Yao, Monotone bipartite graph properties are evasive,
\emph{SIAM Journal on Computing} \textbf{17} (1988), 517--520.


\end{thebibliography}
\end{document}